\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{float}
\floatstyle{ruled}
\newfloat{algorithm}{tbp}{loa}
\floatname{algorithm}{Algorithm}
\usepackage[colorlinks=true,allcolors=blue,pdftitle={Sharp Privacy Costs for Gaussian Posterior Means},pdfauthor={Hossein Esfandiari and Mohammad Hajiaghayi}]{hyperref}
\newenvironment{algorithmic}[1][]{\begin{enumerate}[leftmargin=2em,itemsep=3pt]}{\end{enumerate}}
\newcommand{\State}{\item}
\newcommand{\Require}{\item[]\textbf{Input:} }
\newcommand{\Return}{\textbf{return} }
\newcommand{\For}[1]{\item\textbf{For} #1 \textbf{do}}
\newcommand{\EndFor}{\item[]\textbf{End for}}
\setlist{itemsep=2pt,topsep=4pt}
\AtBeginDocument{\fontsize{10.95}{13.2}\selectfont\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{.05\textwidth}\setlength{\rightmargin}{.05\textwidth}}\item[]\begin{center}\textbf{Abstract}\end{center}}{\end{list}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}

\newcommand{\dd}{\mathrm d}

\newcommand{\smalltitle}[1]{\paragraph{#1}}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\tr}{tr}
\title{Sharp Privacy Costs for Gaussian Posterior Means}
\author{Hossein Esfandiari\\Google Research\\\texttt{esfandiari@google.com}
	\and
	Mohammad Hajiaghayi\\University of Maryland, College Park\\\texttt{hajiagha@umd.edu}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
What does differential privacy cost once sampling error has been accounted for? We determine the minimum expected squared distance from the nonprivate posterior mean in Gaussian location estimation and Gaussian linear regression. Both models have a standard Gaussian prior and unit noise variance. Privacy protects replacement of one record on the entire data universe.

Let $n$ be the sample size, $d$ the dimension, and $(\varepsilon,\delta)$ the privacy parameters. Fix positive $\varepsilon$ and a constant $c$ strictly between zero and one. Let $d$ grow faster than $\log n$ and be at most $n^{1-c}$. Allow additive privacy parameters from zero to $n^{-c}$. Write $L_n$ for $\log(n/d)$ and $L_\delta$ for $\log(1/\delta)$, interpreted as infinity under pure privacy. Let $m$ be the smaller of $L_n$ and $2L_\delta$. The leading terms for location and regression, respectively, are
\[
 \frac{8d^2\min\{L_n,L_\delta\}}{n^2\varepsilon^2}
 \qquad\text{and}\qquad
 \frac{4d^2 m(2L_n-m)}{n^2\varepsilon^2}.
\]
Their different transitions arise because reflection in regression permits a choice of two Gaussian tails. A private mechanism built from a strongly convex score on a family closed under deletion attains both constants. The same leading radii hold for prescribed failure probabilities $\beta_n$ with $\beta_n\to0$ and $\log(1/\beta_n)=o(\log n)$; these conditions define the subpolynomial-confidence regime. The unrestricted mechanisms have finite implementations, with no polynomial running-time guarantee. Polynomial-time procedures attain the sharp location constant when $L_\delta\le(1+o(1))L_n$, even with inverse-polynomial failure, and attain the optimal regression order for inverse-polynomial additive privacy.
\end{abstract}

\section{Introduction}
Suppose a statistician already knows the prior, the sampling law and the loss. For squared loss the posterior mean is optimal. What additional error must the statistician incur to protect a single observation? In high-dimensional Gaussian models, an answer accurate even to a vanishing relative error in the \emph{total} risk can leave this question unresolved. The sampling error dominates the entire privacy cost.

Consider $n$ independent observations conditional on a standard Gaussian parameter in dimension $d$. We study Gaussian location estimation and linear regression with standard Gaussian design, both with unit noise variance. We measure utility by the expected squared distance from the posterior mean given the confidential sample. This distance is exactly the excess Bayes risk. The expectation averages over the model and the mechanism's random choices. Differential privacy, in contrast, constrains every pair of datasets differing by one record, however atypical either dataset may be.

\paragraph{Different transitions for two Gaussian models.}
Let $\varepsilon$ and $\delta$ be the multiplicative and additive privacy parameters. Fix positive $\varepsilon$ and a constant $c$ strictly between zero and one. The standing assumptions are
\[
  \log n=o(d),\qquad d\le n^{1-c},\qquad 0\le\delta\le n^{-c}.
\]
Thus dimension grows faster than the logarithm of sample size but remains polynomially smaller than sample size. We allow pure privacy as well as an additive parameter bounded by an inverse polynomial. All logarithms are natural unless otherwise indicated. Write $L_n$ for $\log(n/d)$ and $L_\delta$ for $\log(1/\delta)$, with value $+\infty$ under pure privacy. Let $L$ be the smaller of these two logarithms, and let $m$ be the smaller of $L_n$ and $2L_\delta$.

Under pure privacy, the leading squared errors for location and regression are $8d^2L_n/(n\varepsilon)^2$ and $4d^2L_n^2/(n\varepsilon)^2$, respectively. Theorem~\ref{pure:thm} gives the full dependence on additive privacy. As $\delta$ decreases, the location cost reaches its pure-private value at $d/n$, whereas regression reaches it already at $\sqrt{d/n}$. In the range between these two scales, making the additive guarantee stronger raises the leading cost for location alone.

\paragraph{Where the second logarithm comes from.}
In the location problem, reflecting one Gaussian noise vector across zero moves the posterior mean in a Gaussian direction. A privacy comparison tests the two tails of the projection of this vector on the direction of the estimation error. Regression introduces a second random quantity. Reflecting the response noise moves the posterior mean by a vector proportional to the product of that noise and the design vector after a linear transformation. We may first select records with large absolute noise, then test a large projection of the design. Selection survives reflection, so we pay the additive privacy penalty only when selection occurs. Optimizing how the two tails share a fixed probability cost gives the regression transition.

\paragraph{From typical samples to global privacy.}
The upper bound faces a complementary problem. Typical data admit a directional score with small sensitivity and a precisely controlled error, yet privacy must hold even after arbitrarily many replacements. We extend the score from a family of lists closed under deletion. Strong convexity then lets us bound the change in its normalizing integral separately from the pointwise change in the density. The normalization uses a vanishing fraction of the privacy budget. The remaining budget determines the sharp radius.

\paragraph{Computation and confidence.}
Chen, Ding, Majid, and McKelvie~\cite{cdmm} give private algorithms preserving the leading Bayes risk and analyze the computational cost of approximating posterior statistics. We determine the smaller excess term, including its constant. Our unrestricted procedures are finite but can require exponential enumeration. For inverse-polynomial additive privacy, polynomial-time procedures achieve the correct order in both models and the optimal constant for location whenever $L_\delta\le(1+o(1))L_n$. For pure location privacy, Section~\ref{sec:barrier} compares our objective with the computational reduction of~\cite{cdmm}. We state its formal estimator-to-distinguisher implication in the admissible dimension range and check the supporting mixture separately. This comparison establishes no computational lower bound for our unit-prior expected-risk objective; none is needed for the statistical characterization.

The optimal squared radius at any fixed confidence has the same leading term as the optimal expected excess risk. By varying how many deletions the extension tolerates, we retain this radius for prescribed failure probabilities $\beta_n$ satisfying $\beta_n\to0$ and $\log(1/\beta_n)=o(\log n)$, the subpolynomial-confidence regime. In the efficient sharp location regime, the radius also holds for any fixed inverse-polynomial failure probability.

\section{Models and main results}\label{sec:models}
All vector norms are Euclidean; matrix norms are operator norms. The positive-part subscript denotes the maximum of its scalar argument and zero, and $\one$ denotes an event indicator. The notation $\widetilde{O}$ suppresses logarithmic factors in the sample size and dimension. Positive constants denoted by $C$, $C_1$, $C_2$, $C_3$, $C_4$, or primed versions may be enlarged; constants may depend on the fixed $\varepsilon,c$ and on a stated fixed exponent for additive privacy or confidence. Subscripts emphasize such dependencies. Lower-case constants in bounds are fixed and positive unless defined by a formula. We suppress the data argument of a mechanism when writing its random output. For an index set $S$, a subscript $S$ on a matrix selects its rows and on a vector selects its coordinates. The identity matrix in dimension $d$ is denoted by $I_d$ (or $I$ when its dimension is clear), and for a mean vector $\mu$ and covariance matrix $\Sigma$ we write $N(\mu,\Sigma)$ for the Gaussian law. Expectations include prior, sample, and mechanism randomness. Unless restricted to a designated subsample, record indices run from one through $n$. All assertions involving asymptotically calibrated algorithms apply for sufficiently large $n$. At smaller sizes a constant output can always ensure privacy.

\paragraph{Privacy convention throughout the paper.} Two datasets are neighbors if one whole record is replaced. Every privacy guarantee below holds on the unrestricted input universe; distributional assumptions enter only the utility analysis. Let $A$ be a randomized mechanism with a measurable output kernel and $K_D$ its output law on dataset $D$. Write $D'$ for a neighboring dataset. For every ordered neighboring pair and measurable event $S$ we require
\[
K_D(S)\le e^\varepsilon K_{D'}(S)+\delta.
\]
This inequality defines central replacement differential privacy and is required on the entire data universe. Pure privacy has zero additive parameter.

We will use adaptive composition, including when a pilot is kept internal. To see the additive accounting, fix two neighbors. For each stage and each common history, take the part of the first conditional law bounded by the second times the stage's multiplicative factor. In densities relative to their sum this is the pointwise minimum of the two indicated densities. The removed mass is at most the stage's additive parameter by the privacy inequality on the event where the first density exceeds the scaled second. Multiplying the retained kernels loses at most the sum of these mass bounds, while the density ratio on the retained part is bounded by the product of the multiplicative factors. Integration and postprocessing give the claimed composition rule.

\paragraph{Gaussian mean estimation.}
Draw a standard Gaussian latent vector $\theta$ and independent standard Gaussian vectors $g_i$. Define observations and empirical mean by
\[
X_i=\theta+g_i,\qquad \bar{X}=\frac1n\sum_{i=1}^nX_i.
\]
The additive-noise model gives one vector per record. The sum in the empirical mean includes every observation exactly once. Completing the square in the joint Gaussian density gives the posterior mean $\mu_*(X)$ and covariance $V_*(X)$,
\[
\mu_*(X)=\frac{n}{n+1}\bar{X},\qquad V_*(X)=\frac{I_d}{n+1}.
\]
The prior contributes unit precision to the $n$ units from the sample. The inverse precision gives the covariance and multiplies the sum of the observations to give the mean.

\paragraph{Gaussian regression.}
Independently of the standard Gaussian prior, draw standard Gaussian covariates $x_i$ and independent standard Gaussian noises $\xi_i$. The response is
\[
y_i=x_i^\top\theta+\xi_i.
\]
This linear observation model pairs each covariate with its noisy response in a single record. Let $X$ now be the matrix with rows $x_i^\top$ and let $y$ be the response vector. The posterior mean is
\[
w_*=(I_d+X^\top X)^{-1}X^\top y.
\]
This follows by completing the square with posterior precision equal to the identity plus the Gram matrix.

For either model let $T(D)$ denote its posterior mean. Define excess risk by
\[
\mathcal{R}(A)=\E\|A(D)-T(D)\|^2.
\]
This error measures the cost of replacing the posterior action by the private output. Conditional expectation gives
\[
\E\|A(D)-\theta\|^2=\E\|T(D)-\theta\|^2+\mathcal{R}(A).
\]
The cross term vanishes after conditioning on the data and the mechanism's independent random coins. The nonprivate risk in location is $d/(n+1)$ by the posterior covariance. In regression it is at least the same value. Indeed, for each design, Cauchy--Schwarz bounds the sum of inverse posterior precision eigenvalues below by $d^2/(d+\tr(X^\top X))$. The expected Gram trace is $nd$, so Jensen's inequality for the reciprocal gives the stated lower bound. Both privacy costs below are smaller by a factor tending to zero since $d/n$ decays polynomially.

Let $\mathcal{R}^*_{\mathrm{mean}}$ and $\mathcal{R}^*_{\mathrm{reg}}$ be the infima over all private mechanisms in the two models, with no computational restriction.
\begin{thm}[Sharp optimal expected excess risk]\label{pure:thm}
Under the standing assumptions in the introduction,
\[
\mathcal{R}^*_{\mathrm{mean}}=(8+o(1))\frac{d^2\min\{L_n,L_\delta\}}{n^2\varepsilon^2}.
\]
Proposition~\ref{prop:twomodels} gives the lower bound, attained by the Gaussian or pure release according to which logarithm is smaller. In regression,
\[
\mathcal{R}^*_{\mathrm{reg}}=(4+o(1))\frac{d^2m(2L_n-m)}{n^2\varepsilon^2}.
\]
Both formulas include pure privacy. Proposition~\ref{prop:twomodels} proves the lower bounds. Theorem~\ref{private} and Section~\ref{pure:main} supply the matching mechanisms.
\end{thm}
\paragraph{Uniformity and the accessible transition.}
All limits in the main theorem take the sample size to infinity with $c$ and $\varepsilon$ fixed. The conclusions hold along every dimension sequence in the stated range, uniformly in the permitted additive privacy parameter. The lower bounds are also uniform over all mechanisms. Equivalently, after fixing any diverging lower envelope for the dimension divided by $\log n$, the errors vanish uniformly over dimensions above that envelope and below the stated upper bound. No common rate is claimed over all choices of that diverging envelope, or over changing $c$ or $\varepsilon$. Constants in efficient or confidence statements may also depend on the fixed exponent specifying those regimes. Within a core event, every deterministic error estimate stated as uniform is uniform over its datasets and directions.

The algebraic crossover values in the leading formulas are
\[
\delta_{\mathrm{mean}}=d/n,\qquad
\delta_{\mathrm{reg}}=\sqrt{d/n}.
\]
These follow by equating $L_n$ to $L_\delta$ and $2L_\delta$, respectively. The location crossover is admissible by the dimension bound. Squaring the condition that $\sqrt{d/n}$ be at most $n^{-c}$ shows that the regression crossover is admissible precisely when
\[
d\le n^{1-2c}.
\]
The exponent drops by twice $c$ because the additive bound is squared. Otherwise only the saturated branch is accessible. In particular this happens for every admissible dimension if $c$ is at least one half. Figure~\ref{fig:transition} shows the two leading formulas. The crossovers describe their asymptotics and need not be exact finite-sample critical points.

The unrestricted mechanisms have finite implementations. Theorem~\ref{private} gives an efficient mean mechanism attaining the sharp answer when the additive-privacy logarithm is no larger asymptotically than the sample-to-dimension logarithm. Theorem~\ref{reg} gives an order-optimal efficient regression mechanism for inverse-polynomial positive additive privacy. Real-arithmetic operation counts charge vector arithmetic and scalar noise sampling. The finite-bit implementation uses recordwise clipping and rounding; for rationally encoded inputs, running time also includes their input length. Polynomial time is asserted only in the stated efficient regimes, with fixed privacy and dimension exponents.

\section{Our Approach and Techniques}\label{sec:approach}
The proof combines a reflection inequality valid for every mechanism, simultaneous control of Gaussian empirical tails, and a globally private construction with the required local error radius. These components serve separate purposes.

\subsection{Reflection and adaptive directions}
Fix the latent parameter and reflect the noise in one record, keeping all other latent variables unchanged. The two datasets are neighbors and have the same distribution. Holding the output fixed, the midpoint between the two posterior targets is invariant under reflection. Projecting the noise onto the direction from the midpoint to the output reverses its sign. Privacy applied to this output event, followed by integration over the data, therefore compares the positive and negative tails.

Figure~\ref{fig:reflection} shows the geometry of the comparison. Let $c_-$ and $c_+$ denote the two reflected posterior targets, $m_0$ their midpoint, and $z$ a fixed proposed output. The direction from $m_0$ to $z$ is the same in the two privacy experiments, even when the realized output was selected adaptively from the full data.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.35]
\coordinate (cm) at (-1.5,0); \coordinate (cp) at (1.5,0);
\coordinate (mid) at (0,0); \coordinate (out) at (.75,1.35);
\draw[gray] (cm)--(cp);
\draw[dashed,gray] (cm)--(out)--(cp);
\draw[-{Latex},thick,blue] (mid)--(out);
\fill (cm) circle (1.5pt) node[below] {$c_-$};
\fill (cp) circle (1.5pt) node[below] {$c_+$};
\fill (mid) circle (1.5pt) node[below] {$m_0$};
\fill (out) circle (1.5pt) node[above] {$z$ (held fixed)};
\node[blue,anchor=east] at (-.2,1.05) {invariant direction};
\end{tikzpicture}
\caption{The reflected posterior targets are $c_-$ and $c_+$, their midpoint is $m_0$, and the proposed output is $z$. Reflecting one record interchanges the targets and preserves their midpoint. The test holds the output fixed, so its direction from the midpoint is unchanged. No independence between the mechanism's output and the sample is required.}
\label{fig:reflection}
\end{figure}

The output direction need not be independent of the sample. It can depend on every observation and every internal random choice. We prove empirical tail estimates simultaneously over the unit sphere: a Euclidean net reduces the problem to finitely many directions, norm concentration permits a small threshold shift between neighboring directions, and multiplicative concentration controls every net point. The number of selected observations must dominate the net's logarithmic size. This requirement produces the sample-to-dimension logarithm.

The mechanism's error norm may have atoms, including at zero. We average the reflection inequality over an independent cutoff in a short interval. Moving the cutoff by the leave-one-out perturbation changes its average probability by at most the perturbation divided by the interval length. Thus no regularity assumption on the output law is needed.

\subsection{The common principles and their sharp radii}
Theorem~\ref{thm:radius-principle} turns selected reflection counts into an error-radius lower bound. Theorem~\ref{thm:hereditary-mechanism} supplies the sharp unrestricted upper bounds under pure privacy and across the regression transition. A Gaussian mechanism supplies the other location regime. To compare their inputs, let $s$ be a positive projection threshold for location, and let $u,v$ be positive residual and projection thresholds for regression. The noise $\xi_i$ is the response noise from the regression model. Table~\ref{tab:architecture} records the lower-bound choices; the actual proof inserts lower-order logarithmic margins.
\begin{table}[H]
\centering
\caption{The two Gaussian specializations of the reflection principle. The projection thresholds are $s$ in location and $v$ in regression; $u$ selects large response noises.}
\label{tab:architecture}
\begin{tabular}{@{}lll@{}}
\toprule
 & Location & Regression\\
\midrule
Selection & All records & Absolute noise at least $u$\\
Projection threshold & $s$ & $v$\\
Leading radius & $2ds/(n\varepsilon)$ & $2duv/(n\varepsilon)$\\
\bottomrule
\end{tabular}
\end{table}
In location, the single Gaussian tail makes the squared threshold asymptotic to twice $L$. Squaring the radius therefore gives the coefficient eight. In regression, the product of the two thresholds replaces that single threshold. Their squared values share a total asymptotic budget of twice $L_n$, while the projection alone pays the additive-privacy constraint. Optimizing their product gives the coefficient four and the factor $m(2L_n-m)$.

For the upper bound, let $s_0$ denote the directional clipping scale and $\lambda$ the exponential-density parameter. The ordinary release has radius asymptotic to $d/\lambda$, with $\lambda$ asymptotic to $\varepsilon/(2s_0)$. Dividing the released sum by $n$ matches Table~\ref{tab:architecture} when $s_0$ is asymptotic to $s$ for saturated location privacy or to $uv$ for regression. For nonsaturated location privacy, the calibrated Gaussian perturbation instead attains the radius governed by $L_\delta$. Under pure privacy the radial potential is already linear at this scale. Below the regression saturation point its quadratic part ends exactly at this scale; the linear upper tail still gives the same leading radius. Thus the two general principles identify and attain the same model-specific threshold product.

\subsection{Allocating two Gaussian tails}
For regression, let $u$ be the positive residual-selection threshold and $v$ the positive projection threshold. The proof constrains the sum of their squared values by twice the sample-to-dimension logarithm, with a lower-order margin. The squared projection threshold is also bounded by twice the additive-privacy logarithm, because the additive error is charged after selection. The squared lower-bound radius is proportional to the product of the squared thresholds.

Let $a$ denote the squared projection threshold. At leading order the allocation is
\[
\max_{0\le a\le\min\{L_n,2L_\delta\}}a(2L_n-a).
\]
The lower bound specifies a nonnegative squared threshold. The upper bound combines the privacy restriction and the restriction to the increasing half of the symmetric product. The objective increases throughout this interval: its derivative is twice the difference between $L_n$ and $a$. The maximum is therefore attained at the right endpoint. This yields the regression expression, while the proof subtracts logarithmic margins to make concentration and the privacy comparison uniform.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.1cm,y=2.1cm]
\draw[-{Latex}] (0,0)--(1.55,0) node[right] {$L_\delta/L_n$};
\draw[-{Latex}] (0,0)--(0,1.2) node[above] {normalized cost};
\draw[densely dashed,gray] (0,1)--(1.4,1);
\draw[blue,thick] (0,0)--(1,1)--(1.4,1);
\draw[red,thick,domain=0:.5,samples=60] plot (\x,{4*\x*(1-\x)});
\draw[red,thick] (.5,1)--(1.4,1);
\draw[densely dashed,gray] (.5,0)--(.5,1);
\draw[densely dashed,gray] (1,0)--(1,1);
\node[below] at (.5,0) {$1/2$};
\node[below] at (1,0) {$1$};
\node[left] at (0,1) {$1$};
\node[blue,anchor=west] at (.65,.42) {mean};
\node[red,anchor=west] at (.18,1.12) {regression};
\end{tikzpicture}
\caption{Leading risk divided by its pure-private value. The mean cost is linear before saturation. The regression cost is quadratic and saturates at half the additive-privacy logarithm required by the mean. Only portions satisfying the standing parameter assumptions are covered.}
\label{fig:transition}
\end{figure}

\subsection{A globally private extension}
A private preliminary estimate transforms each record into a contribution to a sum. Typical transformed datasets satisfy two hereditary conditions: every signed subset has a controlled sum, and every small submatrix has controlled operator norm. Heredity means preservation under deletion. The first condition bounds clipping error in all directions. The second controls the negative curvature introduced by clipping.

We add a quadratic term to the directional score. On a small deletion neighborhood of the hereditary family, the score is strongly convex on the unit ball. For arbitrary datasets, we maximize over admissible sublists and penalize each omitted record. This extension remains strongly convex and changes by a bounded amount under replacement. Its convex conjugate is a differentiable output potential with bounded Lipschitz gradient.

Pointwise sensitivity alone would allocate a constant fraction of the privacy budget to normalization. Integration by parts instead bounds directional second moments under the output density, showing that one record changes the normalizer by a factor with vanishing logarithm. A Hamming-distance extension gives a bound valid on every dataset. A special failure symbol absorbs missing probability mass; when it occurs, the mechanism returns its private pilot. On typical datasets its probability and risk cost are negligible.

\subsection{Radial concentration and efficient procedures}
On the hereditary family, the conjugate is uniformly close to a radial potential centered at the target sum. In the pure-private construction this potential is asymptotically Euclidean distance. Polar integration gives a gamma law for the exactly linear reference potential. Comparison with its upper tail and truncated second moment supplies the leading constant. For approximate-private regression, large residuals use the hereditary-family mechanism while small residuals contribute a translated sum. The conjugate is quadratic near its minimum and linear farther away. Strong convexity bounds the gradient moment-generating function, allowing the translation outside an exceptional event charged to additive privacy.

The efficient mean procedure obtains a private center, clips each observation to a ball around that center, and adds Gaussian noise to the average. Clipping gives a deterministic sensitivity bound on every input and is inactive with high probability under the model. The efficient regression procedure uses disjoint batches for a pilot followed by one private correction using the full sample. A leave-one-out comparison controls the pilot's dependence on each final residual. The finite-precision analysis accounts for preprocessing and probability discretization separately from the statistical event.

\section{Related work}\label{sec:related}
\paragraph{Private approximation of posterior means.}
The central benchmark is Theorem~1.1 of Chen, Ding, Majid, and McKelvie~\cite{cdmm}. We use the numbering of the PDF of their first arXiv version. Under our unit prior the shrinkage matrix is $nI_d/(n+1)$. Their lower requirement on sample size is met here, since for inverse-polynomial target accuracy it is at most dimension times a fixed power of $\log n$, up to constants. At fixed multiplicative privacy and inverse-polynomial failure probability their pure-private location guarantees have Euclidean errors of orders $\widetilde O(d/n)$ and $\widetilde O((d/n)^{3/4}+d/n)$, respectively, for unrestricted and polynomial-time procedures. Projecting the output onto the ball of radius $3\sqrt d$ and using failure probability $n^{-10}$ gives expected excess risks $\widetilde O((d/n)^2)$ and $\widetilde O((d/n)^{3/2})$. Indeed the posterior mean is Gaussian with covariance dominated by $I_d$, so projection incurs a negligible tail error, and the projected output is bounded on failure. Theorem~\ref{pure:thm} identifies the precise logarithm and constant in the unrestricted risk. The efficient sharp result here uses positive additive privacy.

Their Theorems~6.2 and~6.3 likewise distinguish statistical and computational upper bounds for regression. The low-degree comparison requires particular care. The prior and failure probability in their introductory Theorem~1.3 are more restrictive than those in their formal Theorem~5.2. Section~\ref{sec:barrier} gives the unit-prior substitution, checks the hypotheses used by the mixture argument, and separates the regression case.
\paragraph{Posterior sampling and inference after a private release.}
Dimitrakakis, Nelson, Zhang, Mitrokotsa, and Rubinstein~\cite{dnzmr} analyze privacy of posterior sampling under regularity assumptions on likelihood ratios. Their Theorem~8 gives a pure-privacy conclusion under a uniform Lipschitz condition in a specified data metric. Such a condition must be checked for the chosen adjacency relation; unrestricted Gaussian records do not have uniformly bounded likelihood sensitivity under whole-record replacement. Moreover, a posterior draw and an estimate of the posterior mean have different squared-error objectives.

Bernstein and Sheldon~\cite{bs} instead condition on noisy sufficient statistics and account for the privacy mechanism in Bayesian linear regression. Their Section~3 distinguishes the posterior given the released statistics from the posterior given the confidential covariates and responses; bounded data ranges control the sensitivity of the released statistics. Ferrando and Sheldon~\cite{fs} obtain regression sufficient statistics by postprocessing privately released marginal tables for discretized data. Their Proposition~3.2 identifies the required second moments, and privacy follows by postprocessing. These approaches address useful inferential and computational tasks, but do not identify the present leading excess-risk constants.

Recent work continues the distinction between a confidential-data posterior and inference from a private release. Chen, Sanghi, and Awan~\cite{csa} develop particle filtering for the latter posterior, with consistency and Monte Carlo error guarantees under their assumptions. Kazan and Reiter~\cite{kr} study how bounds imposed on data values affect prior specification and posterior inference from noisy Gaussian sufficient statistics. Our prior is fixed and proper, the target is the original posterior mean, and clipping is part of the private algorithm rather than a change to that statistical target.

\paragraph{Population estimation, unknown covariance, and robustness.}
Efficient private distribution learning~\cite{klsu,kmsu} permits substantially broader unknown Gaussian parameters than those considered here. Hopkins, Kamath, and Majid~\cite{hkm} give a polynomial-time pure-private mean estimator for bounded-covariance distributions using a sum-of-squares implementation of the exponential mechanism. Hopkins, Kamath, Majid, and Narayanan~\cite{hkmn} develop a general connection between robust estimation and differential privacy. These results motivate mechanisms based on typical-sample structure, but population accuracy alone leaves the empirical-target excess undetermined.

For unknown covariance, Brown, Hopkins, and Smith~\cite{bhs} and Duchi, Haque, and Kuditipudi~\cite{dhk} give efficient approximate-private mean estimators with nearly optimal sample complexity in Mahalanobis loss. Their covariance adaptation is a different source of difficulty from the exact isotropic constant studied here. Anderson, Bakshi, Majid, and Tiegel~\cite{abmt} give polynomial-time private regression with sample guarantees under unknown Gaussian covariance and adversarial corruption of covariates and responses. Their Problem~1.3 and Theorem~1.4 measure excess prediction loss on fresh data. Their dimension and confidence requirements should not be read as lower bounds for approximating the posterior mean of an uncorrupted isotropic sample. Conversely, our clean-model excess-risk result does not imply their robustness or covariance-adaptation guarantees.

\paragraph{Lower bounds and confidence.}
Cai, Wang, and Zhang~\cite{cwz} prove minimax risk bounds for private estimation over sub-Gaussian distribution classes. The lower bound in their Theorem~3.1 separates a sampling contribution from a privacy contribution; its hard family need not be Gaussian. Acharya, Sun, and Zhang~\cite{asz} develop private versions of Le Cam's, Fano's, and Assouad's methods through couplings and testing reductions. These results provide general ways to establish rates over families of distributions. Our reflection proof exploits a measure-preserving transformation within the specified Gaussian experiment and tracks the two tail probabilities to leading order. Its conclusion is uniform over mechanisms and rules out beating the asserted radius with any fixed positive success probability. That stronger probability statement yields Corollary~\ref{cor:quantile}. Corollary~\ref{cor:subpoly} extends the result to subpolynomially small failure probabilities. Corollary~\ref{cor:polynomial-confidence} gives inverse-polynomial failure in the sharp efficient mean regime.

Cai and Li~\cite{cldp} determine exact local asymptotic minimax constants for fixed-dimensional population targets under pure and approximate central privacy with vanishing privacy parameters. Their separate work~\cite{clzcdp} treats zero-concentrated privacy and Gaussian differential privacy. These are precise efficiency characterizations, but their targets, asymptotic scales and privacy constraints differ from the growing-dimensional, fixed-multiplicative-privacy posterior-mean problem here.

\paragraph{Geometry, calibration, and normalization.}
Hardt and Talwar~\cite{ht} analyze norm-based exponential densities for linear queries, relating privacy error to convex geometry. Nikolov, Talwar, and Zhang~\cite{ntz} study efficient correlated-Gaussian mechanisms and projection for linear queries over histograms. Their query domains and worst-input criteria differ from our prior-averaged experiment. Nikolov and Tang~\cite{nt} study Gaussian mechanisms and lower bounds for empirically unbiased mean estimators on a fixed bounded domain. We permit biased mechanisms and require privacy on an unbounded record universe, so their unbiasedness restriction does not apply to our lower bound. Balle and Wang~\cite{bw} give exact Gaussian-mechanism calibration in terms of the Gaussian distribution function. Optimal calibration within that noise family is separate from optimality over all private estimators; our lower bound supplies the latter comparison in the stated efficient mean regime.

The exponential mechanism~\cite{mt} and smooth sensitivity~\cite{nrs} provide the underlying score-sensitivity and slowly varying calibration principles. Private convex optimization uses both gradient perturbation and exponential densities~\cite{bst}; regularized exponential mechanisms can also be analyzed through strong log-concavity~\cite{gll}. Our sharp construction regularizes a directional score and takes its conjugate. Strong convexity of the score gives a bounded Lipschitz conjugate gradient, which is sufficient for the integration-by-parts estimates. We do not assume that the resulting output potential is globally strongly convex: its tails are linear. The key quantitative step bounds the change in the normalizing integral by a vanishing privacy cost, then extends this control to all inputs with an explicit fallback symbol. This retains the leading utility constant while preserving privacy outside the typical-data family.

\section{Selected reflections and the sharp lower bounds}\label{sec:privacy}
Our lower bounds rule out even a fixed positive probability of beating the stated radius by a fixed fraction. We first derive a comparison that holds for every output law, then verify it for both Gaussian models in a single calculation.

\subsection{The reflection inequality}
\begin{lem}[Selected reflection inequality]\label{lem:general-reflection}
Let $\Omega$ be a measurable latent sample space with probability law $P$. For a latent point $\omega$ in this space, let $D(\omega)$ be a measurable dataset, and let $T$ be a measurable involution preserving $P$. Assume that $D(\omega)$ and $D(T\omega)$ are replacement neighbors or coincide. In the latter case the same privacy inequality holds trivially. Let $S$ be a measurable selection event invariant under $T$. For a proposed output $z$, let $C(\omega,z)$ be a measurable Boolean cutoff and $U(\omega,z)$ a measurable real statistic. Suppose
\[
C(T\omega,z)=C(\omega,z),\qquad U(T\omega,z)=-U(\omega,z).
\]
Thus for the same proposed output the cutoff is unchanged and the statistic changes sign. If $A$ is an $(\varepsilon,\delta)$-private mechanism with a measurable family of output laws and $t$ is positive, then
\begin{align*}
&\Pr\{S,\ C(\omega,A(D(\omega))),\ U(\omega,A(D(\omega)))\ge t\}\\
&\quad\le e^\varepsilon\Pr\{S,\ C(\omega,A(D(\omega))),\ U(\omega,A(D(\omega)))\le-t\}
+\delta P(S).
\end{align*}
The first threshold selects the positive tail. Applying the privacy inequality and then reflecting gives the negative-tail threshold on the right. The additive cost scales with the probability of selection because the privacy comparison is integrated only over selected samples. No independence between the output and the sample is assumed.
\end{lem}
\begin{proof}
For each fixed latent sample define the measurable output set $E_\omega$ by the cutoff and positive-threshold test in the statement. Write $K_D$ for the output law of $A$ on input $D$. Pointwise privacy gives
\[
K_{D(\omega)}(E_\omega)\le e^\varepsilon K_{D(T\omega)}(E_\omega)+\delta.
\]
This is the privacy definition for the fixed neighboring pair and the fixed measurable output set; the event may depend on the fixed latent sample. Integrate only over $S$. The additive term becomes $\delta P(S)$ by integration of the constant. In the second integral change variables by the measure-preserving involution. Selection and cutoff are unchanged, and the signed statistic reverses sign by the two hypotheses. This integral is exactly the negative-threshold probability in the assertion. Joint measurability permits the kernel integrals and completes the proof.
\end{proof}

\begin{lem}[Averaging a perturbed cutoff]\label{lem:cutoff}
Let $R$ be any real random variable, let $h_0,h_1$ be deterministic endpoints with $h_0<h_1$ (their required ordering), and let $b$ be nonnegative. Let $H$ be uniform on the interval between the endpoints and independent of $R$. Then
\[
0\le\Pr\{R\le H+b\}-\Pr\{R\le H-b\}\le\frac{2b}{h_1-h_0}.
\]
Monotonicity gives the lower bound. Conditional on $R$, the two events differ on an interval of cutoff values of length at most $2b$. Dividing by the interval length and integrating gives the upper bound even when $R$ has atoms.
\end{lem}

\begin{lem}[Geometry of a reflected displacement]\label{lem:reflection-geometry}
Let $u$ be a unit vector, let $g,v$ be vectors in the same Euclidean space, let $s$ be positive, and let $\lambda,h$ be nonnegative. Suppose
\[
\lambda(\langle g,v\rangle-s\|v\|)\ge h.
\]
This inequality is the required lower bound on the displacement margin. When $u+\lambda v$ is nonzero, define its projected normalized displacement by
\[
T=\frac{\langle u,g\rangle+\lambda\langle g,v\rangle}{\|u+\lambda v\|}.
\]
If $\langle u,g\rangle\ge s-h$, then $T\ge s$. Conversely, a statistic at most $-s$ requires a projection at most $-s-h$. The latter necessary condition also holds when the denominator vanishes, irrespective of the convention for $T$ there.
\end{lem}
\begin{proof}
Write $q$ for the projection $\langle u,g\rangle$. For the positive implication,
\[
q+\lambda\langle g,v\rangle
\ge s+\lambda s\|v\|
\ge s\|u+\lambda v\|.
\]
The first inequality adds the assumed projection threshold to the displacement margin; the second is the triangle inequality and the unit norm of $u$. For the negative implication,
\[
q\le-s\|u+\lambda v\|-\lambda\langle g,v\rangle
\le-s-\lambda(\langle g,v\rangle-s\|v\|)
\le-s-h.
\]
The first inequality rearranges the negative-statistic condition; the second uses the reverse triangle inequality; the third is the assumed margin. If the denominator vanishes, $u=-\lambda v$ (by rearranging its zero-vector identity), so
\[
q=-\lambda\langle g,v\rangle\le-s-h.
\]
The equality substitutes this identity, and the inequality uses the margin together with $\lambda\|v\|=1$ (because $u$ is a unit vector). In particular the positive antecedent is impossible: the negative bound lies strictly below its required projection threshold because $s$ is positive.
\end{proof}

\subsection{From selected reflections to an error-radius bound}
The reflection comparison becomes useful only after relating its statistic to the error measured from the full-data target. The following finite-sample statement separates that geometric step from empirical concentration. It applies to any measurable mechanism and does not require a density for its output or error norm.

\begin{thm}[A radius bound from selected reflections]\label{thm:radius-principle}
Let $P$ be a probability law on a latent sample space, and write $\omega$ for a point of that space. Let $D$ be its measurable dataset of $n$ records and $\tau$ a measurable vector-valued target. For a proposed output vector $z$ and each record index $i$, suppose a measure-preserving involution changes at most one record. Let $S_i$ be a selection event preserved by that involution, let $c_i$ be an invariant vector, and let $T_i(\omega,z)$ be a real statistic that reverses sign when the latent sample is reflected and the proposed output $z$ is held fixed. All these maps and events are measurable.

Fix a positive threshold $t$, nonnegative displacement bound $b$, and positive error radius $R$. Fix a nonnegative failure bound $q$, and suppose there is a latent-sample event $G$ of probability at least $1-q$. On this event, assume
\[
\|c_i-\tau\|\le b\quad\text{for every }i.
\]
This inequality assumes uniform control of the distance between the invariant centers and the full-data target. Let $\alpha_+$ and $\alpha_-$ be nonnegative constants. For every latent sample in $G$ and every vector $z$ in the radius-$R$ ball about $\tau$, assume
\[
\frac1n\sum_i\one_{S_i}\one_{\{T_i(\omega,z)\ge t\}}\ge\alpha_+,
\qquad
\frac1n\sum_i\one_{S_i}\one_{\{T_i(\omega,z)\le-t\}}\le\alpha_-.
\]
The two empirical bounds must hold for every possible output in the ball, including an output selected adaptively from the sample. Define the average selection probability $\pi$ and the privacy-adjusted count gap $\Delta$ by
\[
\pi=\frac1n\sum_iP(S_i),\qquad
\Delta=\alpha_+-e^\varepsilon\alpha_->0.
\]
We require a strictly positive gap so the positive-tail count dominates its privacy-weighted counterpart. Choose cutoff endpoints $h_0,h_1$ satisfying
\[
b\le h_0<h_1,\qquad h_1+b\le R.
\]
These conditions keep both perturbed cutoffs inside the interval of empirical control. Every replacement-private mechanism $A$ then satisfies
\begin{equation}\label{eq:radius-principle}
\Pr\{\|A(D)-\tau\|\le h_0-b\}
\le
\frac{(\alpha_++e^\varepsilon)q+\delta\pi
      +2e^\varepsilon\alpha_-b/(h_1-h_0)}{\Delta}.
\end{equation}
The three terms respectively account for failure of the empirical event, additive privacy, and movement of the cutoff.
\end{thm}
\begin{proof}
Let $r$ denote the error norm of $A$, and choose a cutoff $H$ uniformly between the two endpoints, independently of the experiment. For a fixed cutoff, use the event that the output lies within that distance of $c_i$. It is invariant when the output is fixed. Average Lemma~\ref{lem:general-reflection} over the record index. On $G$, the triangle inequality includes every index when $r$ is at most $H-b$ and excludes every index when $r$ exceeds $H+b$. The count hypotheses therefore give
\[
\alpha_+\Pr\{r\le H-b\}
\le e^\varepsilon\alpha_-\Pr\{r\le H+b\}
      +(\alpha_++e^\varepsilon)q+\delta\pi.
\]
On $G$, the empirical lower bound applies to the smaller cutoff event and the upper bound to the larger. Dropping $G$ costs at most $\alpha_+q$ on the left and $e^\varepsilon q$ on the right. The selected additive cost is $\delta\pi$ by Lemma~\ref{lem:general-reflection}.

Average this inequality over $H$. Lemma~\ref{lem:cutoff} bounds the difference of the two averaged probabilities by twice the displacement bound divided by the interval length. Move the negative-count coefficient to the left and divide by the positive gap. The probability at radius $h_0-b$ is no larger than the averaged smaller-cutoff probability, by monotonicity. This proves \eqref{eq:radius-principle}, including when the error law has atoms.
\end{proof}

Without a displacement of the center, reflection would make the two latent tails equally likely. The next step is to show that the displacement shifts the two empirical thresholds in opposite directions, producing the required positive gap.

\begin{lem}[Uniform selected Gaussian counts]\label{lem:quantitative-counts}
Let $g_1,\ldots,g_n$ be independent standard Gaussian vectors in dimension $d$. Independently, let $W_1,\ldots,W_n$ be independent Bernoulli variables with common success probability $\pi$. Write $\overline\Phi$ for the upper tail of a standard one-dimensional Gaussian. Fix a nonempty finite set $\mathcal T$ of real thresholds, a net mesh $0<\rho<1$ for a positive subunit covering radius, a relative tolerance $0<\zeta<1$ for the two-sided multiplicative bound, and a norm bound $B_0$ at least $\sqrt d$. Define
\[
p_{\min}=\pi\overline\Phi(\max\mathcal T+\rho B_0),\qquad
q_0=n\exp\!\left(-\frac{(B_0-\sqrt d)^2}{2}\right)
 +4|\mathcal T|(1+2/\rho)^d
       \exp(-\zeta^2np_{\min}/3).
\]
The smallest shifted tail has probability $p_{\min}$. The two terms in $q_0$ control a large sample norm and a count deviation on a net, respectively. Except on an event of probability at most $q_0$, for every unit vector $u$ and every $t$ in $\mathcal T$,
\begin{equation}\label{eq:quantitative-counts}
(1-\zeta)\pi\overline\Phi(t+\rho B_0)
\le\frac1n\sum_i W_i\one_{\{g_i^\top u\ge t\}}
\le(1+\zeta)\pi\overline\Phi(t-\rho B_0).
\end{equation}
The opposing threshold shifts allow passage from a finite net to the whole unit sphere.
\end{lem}
\begin{proof}
A Euclidean $\rho$-net of the unit sphere has at most the displayed net-cardinality factor. Gaussian norm concentration and a union bound put every sample norm below $B_0$ except with probability bounded by the first term of $q_0$. On that event, moving to a net point changes each projection by at most $\rho B_0$, by Cauchy--Schwarz. Without conditioning on the norm event, at each net point and either shifted threshold, the selected indicators are independent Bernoulli variables with mean equal to the selection probability times the relevant Gaussian tail. Multiplicative Chernoff bounds give failure at most twice the exponential term in $q_0$ for each such test, because every relevant mean is at least $p_{\min}$. Union over both shifts, all thresholds and all net points gives the second term. Sandwiching between the two shifted net counts proves the assertion. Changing the unit direction includes the negative-tail tests without an additional event.
\end{proof}

\subsection{A common calculation for location and regression}
For a real $t$ write $p_t$ for $\overline\Phi(t)$. Let $s$ be the positive location threshold, and $u$ and $v$ the positive residual and projection thresholds in regression. Choose them by
\begin{equation}\label{eq:thresholds}
 s^2=2(L-5\log L),\qquad
 u^2=2L_n-m-12\log L_n,\qquad
 v^2=m-12\log L_n .
\end{equation}
The logarithmic margins allow uniform concentration without changing any leading constant. For location, rescale the proposed posterior estimate by $(n+1)/n$ to estimate $\bar X$ instead. This invertible postprocessing preserves privacy and changes every radius by a factor tending to one.

\begin{prop}[Specialization of Theorem~\ref{thm:radius-principle}]\label{prop:twomodels}
In the location experiment let the target $\tau$ be $\bar X$ and the mechanism be the rescaled one. In regression let $\tau$ be $w_*$. Define the reference radius $r_0$ by
\[
 r_0 =
 \begin{cases}
  2ds/(n\varepsilon) &\text{for location},\\
  2duv/(n\varepsilon) &\text{for regression}.
 \end{cases}
\]
These two scales match the reflected projection shift to the privacy parameter. For any fixed $0<\gamma<1/2$, uniformly over private mechanisms $A$,
\[
 \Pr\{\|A-\tau\|\le(1-\gamma)r_0\}=o(1).
\]
The threshold leaves a fixed fractional margin for the shift comparison in the radius theorem, which yields the vanishing probability below. The probability includes all random choices of the mechanism.
\end{prop}

\begin{proof}
\textit{Midpoints and selection.}
In location, reflect the noise $g_i$ to $-g_i$. In regression, reflect $\xi_i$ to $-\xi_i$ and use the sign-adjusted vector $g_i=\sgn(\xi_i)x_i$. For the null event of zero noise take the sign to be zero. The regression event $S_i$ selects absolute noise at least $u$, hence depends only on $|\xi_i|$. The sign is independent of this absolute value, and the Gaussian design is independent and symmetric. Thus the $g_i$ are independent standard Gaussian vectors independent of the entire collection of selection indicators.

Let $B$ denote the matrix carrying a reflected vector into the change of target, $a_i$ the scalar multiplier, $t$ the projection threshold, $\pi$ the selection probability, and $P_0$ the probability of selection and a one-sided Gaussian projection above $t$ in a fixed direction. The two choices appear in Table~\ref{tab:radius}. In either model let $c_i$ be the midpoint between the two targets. For proposed output $z$, set
\[
 c_i=\tau-a_iBg_i/n,\qquad
 T_i=\left\langle g_i,\frac{z-c_i}{\|z-c_i\|}\right\rangle .
\]
The midpoint formula follows from linearity of the empirical mean or, in regression, from linearity of the posterior mean in the responses conditional on the design. At zero displacement use the first coordinate vector in both experiments, independently of the reflected record. Reflection preserves the midpoint and selection and reverses the signed statistic, as required by Lemma~\ref{lem:general-reflection}.

\begin{table}[htbp]
\centering
\caption{Inputs to the radius bound. The last row is a simultaneous upper bound on midpoint displacement for a sufficiently large fixed constant $C$.}
\label{tab:radius}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Location & Regression\\
\midrule
Selection $S_i$ & Entire space & $|\xi_i|\ge u$\\
Matrix $B$ & $I_d$ & $n(I_d+X^\top X)^{-1}$\\
Multiplier $a_i$ & $1$ & $|\xi_i|$\\
Projection threshold $t$ & $s$ & $v$\\
Selection probability $\pi$ & $1$ & $2p_u$\\
Joint probability $P_0$ & $p_s$ & $2p_up_v$\\
Displacement bound $b$ & $2\sqrt d/n$ & $C\sqrt{d\log n}/n$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Uniform counts with a quantitative failure bound.}
Fix a shift $h$ strictly between $\varepsilon/2$ and $\varepsilon/(2(1-\gamma/2))$. Apply Lemma~\ref{lem:quantitative-counts} with thresholds $t-h/t$ and $t+h/t$. Fix $K>3$ to make the error negligible compared with either rare count, and choose
\[
 \rho=n^{-3},\qquad \zeta=1/\log n,\qquad
 B_0=\sqrt d+\sqrt{2(K+2)\log n}.
\]
The mesh gives $\rho B_0=o(1/t)$ since the dimension is sublinear and the threshold has logarithmic square, the tolerance vanishes, and the norm failure in the lemma is $n^{-K-1}$. Mills' ratio at the thresholds in \eqref{eq:thresholds} gives
\[
 p_s\asymp e^{-L}L^{9/2},
 \qquad p_up_v\asymp e^{-L_n}L_n^{11}.
\]
Indeed the Gaussian exponential contributes the powers $5$ and $12$ of the respective logarithms, while the factors $1/s$ and $1/(uv)$ remove powers $1/2$ and $1$. All three thresholds are comparable to $\sqrt{\log n}$. The same tail ratio gives $p_{\min}=(e^{-h}+o(1))P_0$ even after the net shift, because increasing $t$ by $h/t+o(1/t)$ increases half its square by $h+o(1)$ while its ratio to the old threshold tends to one. We have $ne^{-L}\ge ne^{-L_n}=d$ by the minimum defining $L$ and the definition of $L_n$. Thus the Chernoff exponent $\zeta^2np_{\min}/3$ is at least a constant times $d(\log n)^{5/2}$ in location and $d(\log n)^9$ in regression. Both dominate the logarithm $O(d\log n)$ of the net cardinality. Consequently the lemma's failure probability $q_0$ is $O(n^{-K})$, hence $o(p_s)$ or $o(p_up_v)$, respectively.

Gaussian norm concentration also gives $\|g_i\|^2=(1+o(1))d$ simultaneously, with failure $O(n^{-K})$, since $\log n=o(d)$. In regression the Gaussian singular-value bounds give $\|B-I_d\|=O_K(\sqrt{d/n})$ by inverting the normalized Gram matrix after adding $I_d/n$. A Gaussian union bound gives $\max_i|\xi_i|\le C_K\sqrt{\log n}$. These events imply the displacement bounds in Table~\ref{tab:radius}. Their combined failure together with $q_0$ is still $o(P_0)$ by the two tail estimates. All these events concern the latent experiment and hold before choosing any proposed output.

\paragraph{Opposite shifts in the two tails.}
Write $r$ for $\|z-\tau\|$ and $R$ for $(1-\gamma/2)r_0$. For $0<r\le R$, let $w$ be the unit error direction and put $\lambda_i=a_i/(nr)$. On every selected index,
\[
 \lambda_i\big(g_i^\top B g_i-t\|Bg_i\|\big)
 \ \ge\ \frac{(1-o(1))\varepsilon}{2t(1-\gamma/2)}
 \ >\ \frac{h}{t}.
\]
Indeed the parenthesis is $(1+o(1))d$ uniformly, since $B$ approaches the identity and $t=o(\sqrt d)$. Substitute the upper radius and the lower bound $1$ or $u$ on the multiplier, then use the strict upper bound on $h$. Lemma~\ref{lem:reflection-geometry} applied to $w+\lambda_iBg_i$ shows that a projection $g_i^\top w$ of at least $t-h/t$ suffices for $T_i\ge t$. A value $T_i\le-t$ requires a projection at most $-t-h/t$. At zero error the statistic equals $g_i^\top Bg_i/\|Bg_i\|$ on each selected index, so it exceeds $t$ uniformly by the same positive margin. The selected count then dominates every lower count from Lemma~\ref{lem:quantitative-counts} and the negative count is zero.

The two uniform counts and Mills' ratio now permit coefficients $(e^h-o(1))P_0$ and $(e^{-h}+o(1))P_0$ in the radius theorem. Their privacy-adjusted gap is
\[
 \Delta=(e^h-e^{\varepsilon-h}+o(1))P_0=\Theta(P_0).
\]
The first expression subtracts the privacy-weighted negative count from the positive count. Its leading coefficient is positive by the strict lower bound on $h$. In location, $\delta/p_s$ vanishes by the slack in $s^2$. In regression the selected privacy cost divided by $P_0$ is exactly $\delta/p_v$, which tends to zero since $v^2/2\le L_\delta-6\log L_n$ by the definition of $m$ and the margin in \eqref{eq:thresholds}, while the Gaussian tail prefactor loses only a square root of a logarithm. This cancellation of the residual probability is crucial.

Take the two cutoff endpoints to be $(1-0.9\gamma)r_0$ and $(1-0.6\gamma)r_0$. The displacement $b$ is $o(r_0)$ in both models, so the endpoints meet the theorem's range conditions and the displacement divided by their separation tends to zero. In \eqref{eq:radius-principle} the three contributions are therefore $O(q/P_0)$, $O(\delta\pi/P_0)$ and $O(b/r_0)$, all vanishing. The guaranteed radius exceeds $(1-\gamma)r_0$ for sufficiently large $n$, proving the proposition.
\end{proof}

\paragraph{Recovering the constants.}
Multiply the squared radius by the probability of exceeding it, let $n$ grow and then let $\gamma$ decrease to zero. Undoing the location rescaling and using \eqref{eq:thresholds}, the two leading squared radii are
\[
 \frac{4d^2s^2}{(n\varepsilon)^2}
  =(8+o(1))\frac{d^2L}{(n\varepsilon)^2},
 \qquad
 \frac{4d^2u^2v^2}{(n\varepsilon)^2}
  =(4+o(1))\frac{d^2m(2L_n-m)}{(n\varepsilon)^2}.
\]
The first identity uses $s^2\sim2L$. The second uses $u^2\sim 2L_n-m$ and $v^2\sim m$, since all leading logarithms dominate the iterated-logarithmic margins. The joint count constrains the sum of the two squared thresholds, while the selected privacy term constrains only the projection threshold. Maximizing their product as in Section~\ref{sec:approach} explains both branches of the regression formula.

\section{Polynomial-time mechanisms for positive additive privacy}\label{sec:reg}
We now give the efficient upper bounds. Both algorithms use private preliminary estimates, which we call pilots. Privacy is proved for the clipped queries on arbitrary datasets. Concentration is needed only to show that clipping is typically inactive. The listings include finite-precision operations. In the real-arithmetic analysis omit gridding and auxiliary numerical caps, retaining all privacy clipping and output projections. Appendix~\ref{sec:finite} implements the gridded algorithms.

\begin{thm}[Efficient location estimation]\label{private}
Under the standing assumptions with $L_\delta=O(\log n)$, Algorithm~\ref{alg:mean} is replacement private and has
\[
 \mathcal R(A)\le(8+o(1))\,\frac{d^2 L_\delta}{n^2\varepsilon^2}.
\]
The variance calculation below gives this bound. It matches the leading constant of Theorem~\ref{pure:thm} if $L_\delta\le (1+o(1))L_n$ and matches the order throughout the stated range. The algorithm takes $O(nd)$ real operations and admits a polynomial-time implementation for a fixed positive rational $\varepsilon$ and polynomial-bit privacy parameters.
\end{thm}

\paragraph{Two comparisons.}
Take unit multiplicative privacy. In dimension $2^{\lceil\sqrt{\lceil\log_2 n\rceil}\rceil}$ with additive parameter $1/(n\lceil\log_2 n\rceil^2)$, both logarithms are asymptotic to $\log n$. Thus the efficient procedure attains the leading risk $8d^2\log n/n^2$ even with additive parameter $o(1/n)$. In dimension $\lceil n^{1/3}\rceil$ with additive parameter $n^{-2}$, the unrestricted optimum has leading term $(16/3)n^{-4/3}\log n$, whereas our efficient upper bound is three times this value. This comparison leaves open the best achievable efficient constant.
\subsection{An efficient mechanism with the sharp constant}
We prove Theorem~\ref{private} first in real arithmetic. Reserve $\varepsilon_1=\varepsilon/\lceil\log_2 n\rceil$ for centering and assign the balance $\varepsilon_2=\varepsilon-\varepsilon_1$ to the final release. This leaves asymptotically the full budget for the release that determines the constant. First clip all coordinates to $[-\lceil\log_2 n\rceil,\lceil\log_2 n\rceil]$. Use the mean of the clipped data plus independent Laplace noise of scale $2d\lceil\log_2 n\rceil/(n\varepsilon_1)$ per coordinate for a preliminary center $c_0$. This costs $\varepsilon_1$ by the $\ell_1$ sensitivity and the density ratio. For any fixed $K$ except with probability $O(n^{-K})$, coordinate clipping makes no changes and
\[
       \|c_0-\theta\|\le
         C_K\sqrt d\left(\sqrt{\log n/n}+\frac{d\log^3 n}{n\varepsilon}\right).
\]
Use Gaussian coordinate tails for the mean and Laplace tails for the preliminary noise. Thus all records lie in the ball centered at $c_0$ of radius
\[
               R=\sqrt d\big(1+(\log n/d)^{1/4}+1/\log n\big).
\]
This equality defines the clipping radius, with slack for the preliminary-center error and the simultaneous Gaussian norm fluctuations. The stated containment holds with the same failure guarantee by chi-square tails and $d\le n^{1-c}$ (the standing dimensional restriction). For each fixed center, project the records onto that ball. The mean has replacement sensitivity at most $\Delta=2R/n$ (the sensitivity bound obtained from twice the clipping radius divided by sample size). Add independent Gaussian noise with scalar standard deviation
\[
        \sigma=\frac{\Delta}{\varepsilon_2}\big(\sqrt{2\log(4/\delta)}+1+\sqrt{\varepsilon_2}\big).
\]
This equality defines the Gaussian noise scale; the extra terms give a tail bound even at large fixed privacy parameters. 
Indeed for a displacement of length $h\le\Delta$ (the maximal displacement allowed by sensitivity) the privacy loss under the first Gaussian law is normal of mean $h^2/(2\sigma^2)$ and standard deviation $h/\sigma$, by expanding the two log densities. For positive $h$, put $t=\sqrt{2\log(4/\delta)}$ for the desired normal-tail threshold. The standardized privacy threshold satisfies
\[
 \frac{\varepsilon_2\sigma}{h}-\frac{h}{2\sigma}
 \ \ge\ t+1+\sqrt{\varepsilon_2}
       -\frac{\varepsilon_2}{2(t+1+\sqrt{\varepsilon_2})}
 \ \ge\ t.
\]
The first bound uses the sensitivity bound on $h$ and the definition of $\sigma$. For the second, the subtracted fraction is at most half the square root of the stage budget. The Gaussian tail above $t$ is at most $\delta/4$ by its exponential bound. At zero displacement the laws agree. This proves $(\varepsilon_2,\delta/4)$-privacy for the second step conditional on any specified center, hence $(\varepsilon,\delta/4)$ by adaptive composition. Multiply by $n/(n+1)$ and project the answer onto the radius $3\sqrt d$ ball.

Include membership of the posterior mean in the output ball in the success event. Its failure is exponentially small in dimension by the Gaussian norm tail. On the clean success event the mean used in step two is exactly $\bar{X}$. Projection cannot increase the error when the posterior mean belongs to the output ball. On the exceptional event the squared error is at most $18d+2\|\bar{X}\|^2$, giving a contribution $O(d n^{-K/2})$ by Cauchy--Schwarz. The main contribution is at most $d\sigma^2=(8+o(1))d^2L_\delta/(n^2\varepsilon^2)$ (by substituting the calibrated noise, clipping radius, and asymptotically full remaining budget). No independence between the event and the final noise is required for the upper bound.

\begin{algorithm}[htbp]
\caption{Private Gaussian posterior mean}\label{alg:mean}
\begin{algorithmic}[1]
\Require Observations $X_1,\ldots,X_n$; privacy parameters in the efficient regime; the radii, sensitivities, noise scales and budget split defined in this subsection.
\State Clip every coordinate to the prescribed interval and round to the input grid.
\State Compute the clipped average and add coordinatewise Laplace noise using budget $\varepsilon_1$; call the result $c_0$.
\State Round and cap the center as in the finite-precision implementation.
\State Project each observation to the ball of radius $R$ about $c_0$; round each projected record.
\State Average the projected records and add independent Gaussian noise with the rounded, sensitivity-adjusted scale $\sigma$.
\State Multiply by $n/(n+1)$, the posterior shrinkage factor; project to the output ball and round.
\State \Return the resulting vector.
\end{algorithmic}
\end{algorithm}

\subsection{Efficient regression by a final full-sample correction}
\begin{thm}[Efficient regression]\label{reg}
Let $K_\delta$ be a fixed upper bound on $L_\delta/\log n$. Under the same hypotheses as Theorem~\ref{private}, Algorithm~\ref{alg:reg} is replacement private and has
\[
 \mathcal R(A)=O_{\varepsilon,c,K_\delta}\bigl(d^2 L_n^2/n^2\bigr),
\]
which is the optimal order by Proposition~\ref{prop:twomodels}. The algorithm takes $O(nd+d\log n)$ real operations and admits a polynomial-time implementation under the same encoding assumptions as Theorem~\ref{private}.
\end{thm}
\begin{proof}
Fix a large constant $K$ and allow failure $O(n^{-K})$ in the utility analysis. Initialize the pilot at $w=0$ with radius $R=2\sqrt d$, which contains the prior draw except with exponentially small probability in $d$. Partition at most half the data into $J=\lceil 3\log_2 n\rceil$ disjoint batches of size $m_{\mathrm{batch}}=\lfloor n/(2J)\rfloor$. This batch size is distinct from the privacy allocation $m$ in the sharp-risk formula. At each step form the batch average of
\[
                  x_i (y_i-x_i^\top w)
\]
projected record by record onto the radius $C_K\sqrt{d\log n}(1+R)$ ball. Update $w$ by adding this average and independent Gaussian noise calibrated as in the preceding section with sensitivity twice the radius divided by $m_{\mathrm{batch}}$. Use $\varepsilon/2$ as the stage budget in the scale formula and keep $\delta$ in its logarithm, obtaining $(\varepsilon/2,\delta/4)$-privacy. Project each new $w$ onto the ball of radius $3\sqrt d$. Here and below use the Gaussian variance formula with slack, so the stated additive budgets are upper bounds. For any fixed history the current batch is fresh. Each record appears in at most one pilot batch. A change in that batch affects subsequent pilot steps only through its private output, with later batches held fixed. Hence the pilot costs at most $(\varepsilon/2,\delta/4)$.

Fix $\theta$ and the preceding history with $\|w-\theta\|\le R$, the induction hypothesis for the pilot. By independence of the next batch given $\theta$, no clipping is needed in the current batch with the stated high probability. Indeed the residuals are Gaussian of variance $1+\|w-\theta\|^2$ before clipping and $\|x_i\|\le2\sqrt d$ (by simultaneous Gaussian norm concentration) with high probability. For a current batch $b$, let $X_b$ be its design matrix and $\xi_b$ its vector of response noises. For the unclipped update the new error before adding noise is
\[
       (I-X_b^\top X_b/m_{\mathrm{batch}})(w-\theta)+X_b^\top\xi_b/m_{\mathrm{batch}}.
\]
Expanding the response into its signal and noise terms yields these two contributions. Their combined norm is at most $C_K(1+R)\sqrt{d/m_{\mathrm{batch}}}$ by a Gaussian net bound and conditional Gaussian concentration. The noise norm is $O_{\varepsilon,K,K_\delta}(d\log n(1+R)/m_{\mathrm{batch}})$ for $L_\delta=O(\log n)$ (the inverse-polynomial additive-privacy assumption). This is $o((1+R)\sqrt{d/m_{\mathrm{batch}}})$. Thus use the deterministic radius recursion $R_{\mathrm{new}}=C'\sqrt{d/m_{\mathrm{batch}}}(1+R)$ (the deterministic radius recursion justified by the preceding error bound). For example, the multiplier is eventually below one half. After $J$ batches the initial radius contributes at most $2\sqrt d\,2^{-J}$, and the geometric sum of inhomogeneous terms is at most twice the multiplier. Thus the pilot ends within $O(\sqrt{d\log n/n})$ of $\theta$ except on the stated failure event. Constants in the tails can be enlarged before the union bound.

Repeat this update once on \emph{all} $n$ records at the final pilot radius with another $(\varepsilon/2,\delta/4)$ budget. The pilot depends on some records, so we justify clipping separately. For each observation used by the pilot, omit it from its own batch for purposes of analysis, keeping the denominator $m_{\mathrm{batch}}$, the same deterministic radius and the same additive Gaussian noise. Use the resulting pilot $w^{(-i)}$ for that observation. This pilot is independent of record $i$ conditional on $\theta$. We need only a bound by a constant for $\|w^{(-i)}-\theta\|$, and a small prediction change on the removed record. The same pilot induction holds simultaneously for the deleted runs, since at each affected step the Gram factor has only the extra $O(1/m_{\mathrm{batch}})$ bias. Both runs use unclipped updates on the high probability event, and radial projection is nonexpansive. To control the effect of the potentially large initial radius, let $R_j$ denote the incoming radius of batch $j$. The immediate change in that batch is bounded by
\[
        C_K \sqrt{d\log n}(1+R_j)/m_{\mathrm{batch}}.
\]
This bounds the one omitted summand divided by the unchanged batch size, using nonexpansiveness of projection. Each following step contracts differences by at most $\rho=C'\sqrt{d/m_{\mathrm{batch}}}$ (the contraction factor from the Gram bound), using its empirical Gram deviation. Since $R_j\le 2\sqrt d\,\rho^{j-1}+\rho/(1-\rho)$ (by the affine radius recursion), we have $(1+R_j)\rho^{J-j}=O(1)$ (by substitution of that recursion and the chosen number of batches) uniformly. It follows that
$\max_i|x_i^\top(w-w^{(-i)})|\le C_K d\sqrt{\log n}/m_{\mathrm{batch}}=o(1)$ (the inequality follows by propagation through the remaining contractions; the final equality uses the dimensional restriction).
Use $w^{(-i)}=w$ (the definition for an observation unused by the pilot) for records outside the pilot. Apply the Gaussian tail to each deleted prediction conditional on $\theta$ and its deleted pilot within the error bound. Take the union over records before intersecting with the comparison event. The negligible prediction changes then show that all full-sample residuals have absolute value at most $C_K\sqrt{\log n}$, as needed. Tail probabilities can again absorb the union over all deleted runs.

With $G=X^\top X/n$ (the normalized full-sample Gram matrix) the noise-free final update is $w+(X^\top y/n-Gw)$. Its difference from $w_*$ is
\[
              (I-G)(w-w_*)+w_*/n .
\]
This identity follows from the posterior normal equation, which equates $X^\top y/n$ to $G w_*+w_*/n$. The bounds $\|I-G\|=O(\sqrt{d/n})$ (by Gaussian singular-value concentration), $\|w_*-\theta\|=O(\sqrt{d/n})$ (by the Gaussian posterior error distribution and Gram concentration) and the pilot estimate give $O(d\sqrt{\log n}/n+\sqrt d/n)$. The final Gaussian noise has norm $O_{\varepsilon,K,K_\delta}(d\log n/n)$. Project the output to radius $3\sqrt d$ and integrate the exceptional event as in the mean proof, using $\E\|w_*\|^4\le\E\|\theta\|^4$ by conditional Jensen. This gives the claimed expected excess. All privacy bounds use the clipped query on arbitrary input. The clean events serve only in the utility proof.

\end{proof}
\begin{algorithm}[htbp]
\caption{Efficient private regression}\label{alg:reg}
\begin{algorithmic}[1]
\Require Regression records; privacy parameters in the inverse-polynomial additive regime; deterministic batch count, radius recursion and noise calibration specified in the proof.
\State Preprocess every scalar by clipping and gridding; initialize the estimate at the origin and the certified radius as specified.
\For{each of the disjoint pilot batches}
\State Form each residual-gradient vector at the current estimate and project it to the prescribed radius.
\State Average the projected vectors. Add this average and independent calibrated Gaussian noise to the estimate.
\State Project the estimate to the output ball, round in the finite implementation, and update the deterministic radius by its stated recursion.
\EndFor
\State Apply one more clipped, noisy correction using all records and the final pilot radius, with the separate final privacy budget.
\State Project and round the corrected estimate.
\State \Return the resulting vector.
\end{algorithmic}
\end{algorithm}

\section{Purely private preliminary estimates}\label{sec:pilots}
The sharp constructions need pilots even when $\delta$ vanishes. We build them by comparing the query on pairs of typical datasets. The procedure below is finite but may be expensive. Its error guarantees are deliberately less precise than the final constants. Their role is to center the data and bound the cost of a possible fallback.

\subsection{A score for the empirical mean}
We include a direct proof to specify the unrestricted benchmark without an unspecified logarithmic factor. Clip every coordinate to $[-n,n]$ and round to a dyadic mesh of width at most $n^{-50}$. A gridded dataset $y$ is good if its mean has norm at most $3\sqrt d$ and the following bound holds for every nonempty subset $S$ of size $k$ at most $n/2$.
\begin{equation}\label{privgood}
       \left\|\sum_{i\in S}(y_i-\bar{y})\right\|
               \le C(\sqrt{kd}+k\sqrt{\log(en/k)}).
\end{equation}
This inequality defines the subset condition for a good gridded dataset; its probability under the model is established next. 
Use constants enlarged slightly to allow rational rounding of the right sides. For the clean Gaussian data each sum before gridding is isotropic Gaussian of coordinate variance $k(1-k/n)$, so the norm tail and $\binom nk\le(en/k)^k$ (by the elementary binomial-coefficient estimate) give failure $e^{-\Omega(d)}$ for the union, taking $C$ sufficiently large. The same order controls the mean tail, and gridding has negligible effect. If two good datasets differ in a positive number $k$ of records at most $n/2$, at least half the records coincide. Subtract the two centered sums in \eqref{privgood} on the differing positions. The difference is $n-k$ times the difference of the means, since the uncentered difference on those positions is $n$ times that difference. Divide by $n-k$ and absorb the factor of at most four into the constant. The resulting difference of means has norm at most
\[
          C(\sqrt{kd}+k\sqrt{\log(en/k)})/n
                     \le C'(k+d)\sqrt{L_n}/n .
\]
For the inequality, the arithmetic--geometric mean inequality bounds the first summand by half the sum of the subset size and dimension, and the logarithmic scale is eventually at least one. For the other summand use $k\le d$ (the first size case) and monotonicity of $k\sqrt{\log(en/k)}$, or $k>d$ (the complementary size case) and $\log(en/k)\le1+L_n$ (by monotonicity of the logarithm and the definition of the sample-to-dimension scale).

Let $d_H$ denote Hamming distance between ordered datasets, namely the number of replaced records. Put $a=\sqrt{L_n}/n$, the chosen output-distance scale, and, for an input dataset $x$ and proposed output vector $z$ in the radius $4\sqrt d$ ball, consider the score
\[
        s_x(z)=\min_{y\ \text{good}}
           \{d_H(x,y)+\|z-\bar{y}\|/a\}.
\]
The minimum is over a finite nonempty set, which contains the all-zero list. A replacement changes each Hamming distance by at most one. Taking a minimum preserves this sensitivity on every gridded input. Output with density proportional to $\exp(-\varepsilon s_x(z)/2)$ and rescale by $n/(n+1)$. The two factors in the normalized density ratio prove pure privacy. For good $x$ the score is at most $\|z-\bar{x}\|/a$ and at least
$\min\{n/2,c_1\|z-\bar{x}\|/a-C_1 d\}$ by the mean difference bound. Indeed for nearby good candidates the triangle inequality bounds the distance to $\bar x$ in units of $a$ by the candidate output cost plus $C^\prime(k+d)$, and distant candidates already pay the Hamming threshold. The normalizer is at least the volume of the ball of radius $ad$ times $e^{-\varepsilon d/2}$, by integrating around $\bar{x}$. This ball fits inside the output domain because $ad$ tends to zero. To bound the tail let $j$ be a nonnegative integer and use shells $j ad\le\|z-\bar{x}\|\le (j+1)ad$ (the first inequality imposes the inner shell radius; the second imposes its outer radius). The contribution to probability from the linear part of the score bound is at most
$(j+1)^d\exp(C_\varepsilon d-c_\varepsilon jd)$ on each shell. For arbitrary real numbers $u,v$, this follows from $e^{-\min(u,v)}\le e^{-u}+e^{-v}$ (because the left side is the larger of the two terms on the right). The other part costs at most $\exp(-\varepsilon n/4+O_\varepsilon(d\log n))$ over the entire ball, which is exponentially small. For $j$ above a sufficiently large constant, the displayed shell factor is at most $\exp(-c_\varepsilon jd/2)$, since $\log(j+1)$ grows sublinearly. Weight these probabilities by $(j+1)^2(ad)^2$ and sum to obtain expected squared error $O_\varepsilon((ad)^2)$. The bad-data contribution is negligible by the output bound and $d/\log n\to\infty$ (by the standing dimension assumption).

This unrestricted construction can use finite randomness without additive privacy loss. Round the sampled output to a finite mesh of width at most $n^{-50}$, use half the available privacy budget as the privacy parameter in the score rule, and approximate the resulting cell probabilities multiplicatively to factors $e^{\pm\varepsilon/8}$ by a normalized dyadic law. One may use the containing cube instead of the ball to avoid boundary cells, since its extra log-volume is $O(d\log n)$. All probabilities are positive and computable by finite enumeration and integration of continuous functions on a compact box with explicit Lipschitz bounds. The resulting ratio remains below $e^\varepsilon$ and the multiplicative change preserves the order of the squared loss. The cube also preserves the negligible bad-data contribution. The construction can be expensive. This proves an unrestricted upper bound of the correct order, since $L_n/L$ stays bounded in the stated range, with a constant that may depend on $c$.

\subsection{A score for regression}
Omit the location shrinkage. Use the score with scale $a=L_n/n$, replacing the empirical mean of a good dataset by its ordinary least-squares (OLS) estimate $w$. Require $\|w\|\le3\sqrt d$ and $X^\top X\succeq nI/2$ so the parameter remains bounded and the normal equations are well conditioned. Fix a sufficiently small positive absolute constant $c_0$. For every nonempty subset $S$ of $k$ rows with $k\le c_0 n$, the size range used for stability under deletion, also require
\[
       \|X_S\|\le C(\sqrt d+\sqrt{k\log(en/k)}),\qquad
       \|(y-Xw)_S\|\le C(\sqrt d+\sqrt{k\log(en/k)}).
\]
The Gaussian matrix norm tail and a union bound give the first subset condition. Conditional on $X$, the OLS residual is a projection of the independent standard noise, with covariance bounded above by $I$, so the same union bound proves the second. The full Gram condition fails with probability exponentially small in dimension by Gaussian singular-value concentration. Given a design satisfying that condition, the OLS estimate is Gaussian with covariance $I+(X^\top X)^{-1}$ by independence of prior and observation noise. Its norm test therefore has the same exponential failure bound. On this common success event, $\|w-w_*\|\le C\sqrt d/n$ because the difference equals $(I+X^\top X)^{-1}w$ by the normal equations, and both factors have just been bounded. 

For $k\le c_0 n$ (the range preserving the stated common-row Gram bound) the Gram matrix on the common rows is at least $nI/4$ by choosing $c_0$ small after fixing the subset constants. Indeed the removed Gram norm is at most $2C^2(d+c_0 n\log(e/c_0))$ by squaring the design bound and using monotonicity in the subset size. This is eventually below a quarter of the sample size. If two good datasets differ in those $k$ records, the common-row normal equations at each OLS solution have residual in norm at most $C(d+k\log(en/k))$, by subtracting the missing rows. Inverting the common Gram matrix bounds the difference by $C(d+k)L_n/n$. Here $k\log(en/k)$ is at most $(d+k)(1+L_n)$ by splitting at dimension as in the location proof. 

The shell proof applies with $c_0 n$ in place of $n/2$. Finite gridding as in the mean proof is valid using caps $n^3$, mesh $n^{-40}$ and slack in the good-set bounds, since inversion on the good event has norm $O(1/n)$ and all data norms are polynomially bounded. The good family is nonempty for large samples by its probability bound. For any finite implementation one can check nonemptiness before use and return a constant on all inputs if the test fails. This proves the order upper bound.

\section{Sharp mechanisms on the full input universe}\label{pure:main}
We first construct a private release of a sum. The key estimate concerns its normalizing integral. A bound on the worst possible change of the score would lose a constant factor. Instead we bound an average directional derivative and extend the resulting normalizer estimate to arbitrary inputs. We then verify the hypotheses for Gaussian location, regression under pure privacy, and regression below its saturation point.
\subsection{A private mechanism for sums on a good family}
We give a construction for records $g_i\in\R^d$ capped at norm $B$ and gridded on a finite universe. The target is $\sum_i g_i$. Use
\[
 \ell=L_n,\qquad \eta=\ell^{-1/12},\qquad
  s_0=\begin{cases}\sqrt{2\ell}&\text{mean},\\ \ell&\text{regression},\end{cases}
 \qquad s=(1+4\eta)s_0,\quad k_0=\lceil\ell^{1/3}\rceil .
\]
The common slack $\eta$ allows clipping slightly above the relevant projection scale $s_0$. The deletion allowance $k_0$ will control the probability of returning the pilot. 
Let $m_0$ be the auxiliary record scale: set $m_0=1$ (the mean-model choice) for the mean and $m_0=\log n$ (the regression choice) for regression. Take $B=C\sqrt{d m_0}$ (the deterministic record cap), with a sufficiently large fixed constant $C$. The notation here is local to the privacy argument. In both cases
\begin{equation}\label{pure:scales}
    B^2=O(d s_0^2/\ell),\qquad
        \kappa=\eta d s_0,\qquad
        B/\sqrt{s\kappa}=O((\eta\ell)^{-1/2})=o(\eta).
\end{equation}
The first bound follows by substituting the two choices of $m_0$ and $s_0$ and using comparability of the logarithmic scales. The middle equality defines the curvature. The next bound substitutes the scale and curvature definitions, and the final little-oh relation uses the chosen twelfth-root decay of the slack. 
Define the endpoint $s_1=(1+2\eta)s_0$ (the upper endpoint of the unclipped interval). Let $\phi$ be an odd continuously differentiable function on the real line. For a real argument $t$, it equals $t$ on $0\le t\le s_1$ (the lower bound restricts to nonnegative arguments; the upper bound selects the unclipped interval), then has derivative decreasing linearly from one to zero on $[s_1,s]$, and is constant thereafter. In particular $|\phi(t)|\le\min(|t|,s)$ (by the definition of the clipping function) and $|\phi''|\le 1/(\eta s_0)$ (by its piecewise linear derivative and the width of the interpolation interval) wherever the second derivative exists.

A family of lists is hereditary if it contains every sublist of each member. We use a hereditary core $\mathcal{H}$ and its enlargement $\mathcal{G}$ by allowing deletion of at most $k_0$ records to reach the core. Both include the empty list. For every list $J$ in $\mathcal{G}$ and direction $u$ in the closed unit ball, define the function by
\begin{equation}\label{pure:score}
         F_J(u)=\kappa\|u\|^2/2+\sum_{i\in J}\phi(g_i^\top u).
\end{equation}
The quadratic term regularizes the sum of clipped projections. Assume for now that this regularized score is $\kappa/2$-strongly convex. We verify this assumption by controlling the records in the clipping interval. For arbitrary lists $D$ of at most $n$ records use the extension
\[
 F_D(u)=\kappa\|u\|^2/2+
   \max_{J\subseteq D,\ J\in\mathcal{G}}
           \left\{\sum_{i\in J}\phi(g_i^\top u)-s(|D|-|J|)\right\}.
\]
The extension charges $s$ for each omitted record. The charge covers the absolute value of any summand by the clipping bound. 
\begin{lem}[Strongly convex extension]\label{lem:extension}
The extension agrees with the original score on the enlarged hereditary family and is strongly convex with half the prescribed curvature on every dataset. For addition of one record $g$,
\begin{equation}\label{pure:increment}
-s\le F_{D+g}(u)-F_D(u)\le\phi(g^\top u).
\end{equation}
The first inequality retains a maximizing old sublist; the second removes the new record from a maximizing new sublist and uses heredity. Replacement consequently changes the score in absolute value by at most twice the clipping level.
\end{lem}
\begin{proof}
On the enlarged family, using every record attains the maximum: dropping a summand cannot help because every summand is bounded below by the negative clipping level. This gives agreement. For any fixed admissible sublist, the score with its deletion penalty has the asserted strong convexity; their maximum preserves the same curvature. For the upper increment bound, if a maximizing sublist contains the inserted record, remove it and use heredity to obtain an admissible old sublist. Otherwise the increment is at most the negative deletion penalty, which is bounded above by the new clipped contribution. For the lower increment bound, retain a maximizing old sublist and pay the one new deletion penalty. A replacement is a deletion followed by an insertion, giving the stated absolute bound.
\end{proof}

Choose $\varepsilon'=(1-10\eta)\varepsilon$ (the privacy budget reserved for the main score) for large $n$ and $\lambda=\varepsilon'/(2s)$ (the density parameter calibrated to twice the clipping level). For an output vector $z$ in Euclidean $d$-space, define
\[
 f_D(z)=\max_{\|u\|\le1}\{\langle z,u\rangle-F_D(u)\},\qquad
 p_D(z)=\exp(-\lambda f_D(z)),\quad Z_D=\int_{\R^d}p_D(z)\,\dd z .
\]
The unit-ball conjugate $f_D$ acts as a potential for the unnormalized density $p_D$, with normalizing integral $Z_D$. 
The density is integrable because the score is bounded on the compact unit ball, so its conjugate has at least linear growth at infinity. Let $u_D(z)$ denote the unique maximizing direction in the conjugate, and write $\E_D$ for expectation under its normalized exponential density.
\begin{lem}[Conjugate gradient and directional second moment]\label{lem:gradient}
The conjugate is differentiable, its gradient is $u_D$, and this gradient is Lipschitz with constant $2/\kappa$. For any vector $g$,
\begin{equation}\label{pure:fisher}
\E_D[(g^\top u_D(z))^2]\le\frac{2\|g\|^2}{\lambda\kappa}.
\end{equation}
The inequality follows from integration by parts and the gradient Lipschitz bound, with details below.
\end{lem}
\begin{proof}
Strong convexity makes the maximizing direction unique. For two output vectors $z,z'$, applying the two variational inequalities at their maximizers and adding their curvature gains gives
\[
\langle z-z',u_D(z)-u_D(z')\rangle\ge\frac\kappa2\|u_D(z)-u_D(z')\|^2.
\]
This inequality results from adding the two strong-convexity inequalities for the constrained score. Cauchy--Schwarz gives the asserted Lipschitz constant. The two supporting inequalities for the conjugate then show that its derivative is the maximizing direction.
Integrate the derivative of the product of $g^\top\nabla f_D$ and the unnormalized density along $g$. The first factor is Lipschitz. Its derivative along $g$ exists almost everywhere, is nonnegative by convexity and is bounded by $2\|g\|^2/\kappa$ by the Lipschitz estimate. The boundary term vanishes because the gradient is bounded and the density has exponential tails. Fubini is justified by those same bounds. Dividing the resulting identity by the normalizer and the positive density parameter gives the displayed second-moment estimate.
\end{proof}

Let $b$ denote one quarter of $\eta\varepsilon$, the budget reserved for a normalizer comparison.
\begin{lem}[Control of the normalizing integral]\label{lem:normalizer}
If inserting one capped record keeps the list length at most $n$, insertion increases the normalizing integral by at most the factor $e^b$, for the normalizer budget just defined. The reverse bound also holds whenever the enlarged dataset belongs to the admissible family.
\end{lem}
\begin{proof}
Test $f_{D+g}$ at the old maximizer. By \eqref{pure:increment},
\begin{equation}\label{pure:zn}
 \frac{Z_{D+g}}{Z_D}
      \le\E_D e^{\lambda\phi(g^\top u_D(z))}
      \le 1+C_\varepsilon B\sqrt{\lambda/\kappa}
      \le e^{b},\qquad b=\eta\varepsilon/4 .
\end{equation}
The first inequality evaluates the new conjugate at the old maximizing direction; the second uses the elementary exponential bound and the directional second-moment estimate; the third uses the chosen scales. The final equality defines the normalizer budget $b$. 
Here $|e^x-1|\le e^{\varepsilon/2}|x|$ (by the mean value theorem for the exponential) for $|x|\le\varepsilon/2$ (the interval on which that derivative bound is used), and we used \eqref{pure:fisher} and \eqref{pure:scales}. If $D+g\in\mathcal{G}$, the increment in \eqref{pure:increment} equals $\phi(g^\top u)$ exactly. Testing in the reverse direction at the new maximizer gives the same upper bound on $Z_D/Z_{D+g}$. Consequently for any full list $D$ and any full $H\in\mathcal{G}$,
\[
                   Z_D\le Z_H \exp(2b\,d_H(D,H)).
\]
First delete the differing records from $H$, then insert their replacements. Here $d_H$ is the Hamming distance defined in the preliminary pure-private construction.

\end{proof}

\smalltitle{A slowly varying upper bound on the integral.}
Let $\mathcal{H}_n$ be the nonempty core of lists of length $n$, and let $\operatorname{dist}(D,\mathcal{H}_n)$ be its Hamming distance from $D$. On the finite universe of full lists set
\[
  \widehat{Z}_D=\max_{D'} Z_{D'}e^{-2b d_H(D,D')},\qquad
  a_D=\left(1+\exp\{b(\operatorname{dist}(D,\mathcal{H}_n)-k_0/2)\}\right)^{-1}.
\]
The envelope discounts each alternative normalizer according to its distance from the input, while the logistic factor controls acceptance. In particular, $\widehat{Z}_D\ge Z_D$ (by taking the original dataset in the defining maximum) everywhere and equality holds for full lists in $\mathcal{G}$ by the Hamming comparison in Lemma~\ref{lem:normalizer}. Release an output on $\R^d$ with subprobability density $a_D p_D/\widehat{Z}_D$, and output a special symbol $\bot$ for the remaining mass.

\begin{prop}[Privacy on every input]\label{prop:global-privacy}
The subprobability release with its fallback symbol is purely private with log likelihood-ratio bound $\varepsilon'+3b$ on every ordered neighboring pair. On the core, the fallback probability is at most $\exp(-bk_0/2)$.
The privacy bound follows from score sensitivity, smooth normalization, and the symbol comparison; the fallback bound follows from the acceptance-factor definition.
\end{prop}
\begin{proof}
For replacements the log density changes by at most $\varepsilon'+3b$ by the pointwise score bound, the $2b$-Lipschitz property of $\log\widehat{Z}_D$ and the $b$-Lipschitz property of $\log a_D$. If both datasets belong to $\mathcal{G}$, the symbol probability is $1-a_D$, with log change at most $b$. Otherwise both distances to $\mathcal{H}_n$ are at least $k_0$, since a full list within $k_0$ replacements of the core lies in $\mathcal{G}$. Both symbol probabilities are then between $1-e^{-b k_0/2}$ and one. Their log ratio is at most $b$ for large $n$, since $b k_0$ grows as a positive power of $\ell$. This proves pure privacy on every neighboring pair. On the core the symbol probability is at most $e^{-b k_0/2}$, smaller than any negative power of $\ell$. Using a preliminary private estimate in this event will suffice.

\end{proof}

\begin{algorithm}[htbp]
\caption{Unrestricted release of a sum}\label{alg:unrestricted}
\begin{algorithmic}[1]
\Require A capped, gridded list $D$; the hereditary core and its deletion enlargement; the clipping, curvature and privacy parameters defined in this section.
\State Enumerate admissible sublists and form the strongly convex extended score $F_D$.
\State Form its unit-ball conjugate $f_D$ and the unnormalized exponential density $p_D$.
\State Compute the normalizing integrals for the finite family of full lists to the precision specified in the implementation paragraph.
\State Form the Hamming-distance upper envelope $\widehat{Z}_D$ and the acceptance factor $a_D$.
\State Sample from the subprobability density $a_Dp_D/\widehat{Z}_D$, assigning all remaining probability to the symbol $\bot$.
\State \Return the vector or the symbol internally. The outer estimator uses its private pilot on fallback and otherwise applies its prescribed translation and rescaling before release.
\end{algorithmic}
\end{algorithm}

\subsection{A common mechanism theorem and quantitative radial tails}\label{sec:common-mechanism}
The construction has a finite-sample form that separates deterministic privacy conditions from the distributional argument used to verify them. Its utility bound covers both the nearly linear potential of the pure mechanisms and the quadratic-to-linear potential at the regression transition.

\begin{thm}[Private release from a hereditary family]\label{thm:hereditary-mechanism}
Fix a finite universe of vectors in $\R^d$ of norm at most $B$, a hereditary family $\mathcal H$ with a nonempty set $\mathcal H_n$ of full lists, and a positive integer deletion allowance $k$. Let $\mathcal G$ consist of lists that enter $\mathcal H$ after deletion of at most $k$ records. Let $s$ be a positive clipping level. Let $\phi$ be an odd, continuously differentiable, computable function such that, for every real argument $t$,
\[
|\phi(t)|\le\min\{|t|,s\}.
\]
This inequality assumes both contraction of the absolute value and clipping at the specified level; contraction is needed for the normalizer comparison. Fix positive parameters $\kappa,\mu,\lambda,b$. On the unit ball, assume that every regularized score for a list in $\mathcal G$ is strongly convex with parameter $\mu$. Use the extended score, conjugate, normalizing upper envelope and logistic acceptance factor defined above, with deletion allowance $k$ and these parameters. Suppose
\begin{equation}\label{eq:common-privacy-conditions}
e^{\lambda s}B\sqrt{\lambda/\mu}\le b,
\qquad e^{-bk/2}\le1-e^{-b}.
\end{equation}
The first inequality reserves enough budget for a one-record normalizer comparison. The second reserves enough budget for the fallback-symbol comparison away from the enlarged family. The mechanism is purely private on every input with multiplicative privacy parameter $2\lambda s+3b$. On a core dataset its fallback probability is at most $e^{-bk/2}$.

For a core dataset $D$ with records $g_i$, let $t_D$ be the sum of its records. Suppose its clipping error is bounded by a nonnegative number $H$, in the sense that
\[
\sup_{\|u\|\le1}\left|
\sum_{i\in D}\phi(g_i^\top u)-\langle t_D,u\rangle
\right|\le H.
\]
The inequality in the supremum specifies the unit ball, and the final inequality assumes uniform error relative to the linear score. Suppose also that $\lambda\kappa\le d$, the curvature restriction placing the quadratic part below the relevant radial scale. Define that scale $R_*$ and the tail function $I$, whose argument $a$ is positive, by
\[
R_*=d/\lambda,\qquad I(a)=a-\log(1+a)\quad(a>0).
\]
The scale $R_*$ is the mean radius for the corresponding linear potential, and $I$ is the upper-tail rate for its gamma law. For an ordinary output $Z$ and every positive $a$, conditional on an ordinary release,
\begin{align}
\Pr\{\|Z-t_D\|\ge(1+a)R_*\mid Z\ne\bot\}
&\le 8\sqrt d\exp\{2\lambda H-dI(a)\},\label{eq:common-tail}\\
\E[\|Z-t_D\|^2\mid Z\ne\bot]
&\le (1+a)^2R_*^2
 \left[1+8\sqrt d(1+1/d)e^{2\lambda H-dI(a)}\right].\label{eq:common-moment}
\end{align}
The first estimate compares the radial tail to a gamma tail. The second controls the contribution above the same cutoff by the truncated second moment of the gamma law.
\end{thm}
\begin{proof}
Lemma~\ref{lem:extension} uses only heredity, bounded clipping, and strong convexity of admissible scores. Its proof therefore retains curvature $\mu$ and replacement sensitivity twice the clipping level. The conjugate gradient is Lipschitz with constant the reciprocal of $\mu$, by the two variational inequalities in Lemma~\ref{lem:gradient}. Its integration-by-parts argument gives, for any capped record vector $g$,
\[
\E_D[(g^\top\nabla f_D)^2]\le\frac{\|g\|^2}{\lambda\mu}.
\]
The inequality integrates the directional Hessian of the conjugate, bounded by the squared norm of the direction divided by the strong-convexity parameter. Exponential tails and the bounded gradient justify the boundary limit. \par
\begin{samepage}
The exponential mean-value bound then gives
\[
\frac{Z_{D+g}}{Z_D}
\le1+e^{\lambda s}B\sqrt{\lambda/\mu}\le e^b.
\]
The first inequality uses contraction of $\phi$ to bound its absolute contribution by the absolute projection, then combines the score-increment comparison with Cauchy--Schwarz and the directional second moment. The second uses the first condition in \eqref{eq:common-privacy-conditions} and the exponential's lower tangent bound at zero.\par
\end{samepage}
The reverse insertion comparison holds inside $\mathcal G$, where the score increment is the clipped contribution. Deleting differing records from a full list in $\mathcal G$ and then inserting their replacements gives the normalizing upper envelope with log sensitivity twice $b$, as in Lemma~\ref{lem:normalizer}.

The vector-output density has log sensitivity at most twice the clipping level times $\lambda$, plus twice $b$ from the envelope and $b$ from logistic acceptance. If both neighbors are in $\mathcal G$, their fallback probabilities have log ratio at most $b$. Otherwise both distances from the full core are at least $k$: a full dataset within $k$ replacements of a core dataset enters the hereditary core by deleting its modified records. Their fallback probabilities are consequently between $1-e^{-bk/2}$ and one. The second condition in \eqref{eq:common-privacy-conditions} bounds their ratio by $e^b$. This proves privacy for vector and symbol events on every input. On the core the envelope is the exact normalizer, and logistic acceptance gives the asserted fallback bound.

For utility, define the radial function $\psi_\kappa$ on nonnegative radii $r$ by
\[
\psi_\kappa(r)=
\begin{cases}r^2/(2\kappa),&r\le\kappa,\\
r-\kappa/2,&r>\kappa.\end{cases}
\]
This is the conjugate of the constrained quadratic regularizer. Its maximizing vector has length $r/\kappa$ up to radius $\kappa$ and length one thereafter. Uniform score error at most $H$ changes its conjugate by at most $H$, by taking suprema of the pointwise comparisons. Normalization compares the ordinary-output density with the density proportional to the exponential of $-\lambda\psi_\kappa(\|z-t_D\|)$ by factors between $e^{-2\lambda H}$ and $e^{2\lambda H}$.

Let $Y$ be gamma with shape $d$ and rate one. Above radius $R_*$, which is at least $\kappa$ by hypothesis, polar integration gives the gamma radial integrand times a radius-independent constant. Bound the normalizing integral below by its portion between $R_*$ and $R_*+1/\lambda$. Under the gamma law,
\[
\Pr\{d\le Y\le d+1\}\ge\frac1{8\sqrt d}.
\]
By Stirling's upper bound the density at the left endpoint is at least the reciprocal of $e^{1/12}\sqrt{2\pi d}$, and throughout the interval it decreases by at most a factor $e$. This lower bound exceeds the displayed constant. Thus any nonnegative reference radial integral supported above $R_*$ is at most $8\sqrt d$ times its gamma counterpart after rescaling by $\lambda$.

For positive $a$, exponential Markov with parameter $a/(1+a)$, using the gamma moment-generating function and its second derivative, gives
\[
\Pr\{Y\ge(1+a)d\}\le e^{-dI(a)},\qquad
\E[Y^2\one_{\{Y\ge(1+a)d\}}]
\le d(d+1)(1+a)^2e^{-dI(a)}.
\]
The two threshold tests restrict to the same upper tail. For the probability estimate multiply the gamma moment-generating function at the stated parameter, namely $(1+a)^d$, by $e^{-ad}$ from the cutoff. For the truncated moment use the second derivative there, which multiplies that bound by $d(d+1)(1+a)^2$. Multiply by the radial-normalization and score-comparison factors for \eqref{eq:common-tail}. Bound squared radius below the threshold by its squared endpoint, apply the second gamma estimate above it, and divide by $\lambda^2$ for \eqref{eq:common-moment}.
\end{proof}

This theorem explains both sharp upper constructions using the same scale. In the pure mechanisms the curvature is smaller than $R_*$ by a factor tending to zero; in approximate-private regression it equals $R_*$. Both give the required leading upper bound on the radius when the score-comparison exponent and the logarithm of dimension are negligible compared with dimension. A conditional tail probability is obtained by choosing $a$ so that $dI(a)$ exceeds the sum of $2\lambda H$, the logarithm of $8\sqrt d$, and the logarithm of the reciprocal tail probability. The unconditional failure probability also includes bad-data and fallback probabilities; these terms cannot be discarded at a vanishing confidence level.

\smalltitle{Utility on the core.}
\begin{lem}[Radial utility]\label{lem:radial}
For the scales and core conditions in this subsection, if the total clipping error is uniformly of smaller order than dimension times the directional scale, then the conditional mean-squared error of an ordinary output is at most the squared radial scale times a factor tending to one. More precisely, the bounds in \eqref{pure:utility} hold uniformly over the core.
\end{lem}
\begin{proof}
Suppose that for all unit-ball $u$ the core satisfies
\begin{equation}\label{pure:margin}
 \sum_i (|g_i^\top u|-s_1)_+\le o(d s_0)
\end{equation}
uniformly. This inequality is the assumed uniform clipping-error margin used by this lemma. Define $z_0$ as the target sum and let $H$ be the supremum of the clipping error in \eqref{pure:margin}. The concrete clipping is nondecreasing, agrees with the identity up to $s_1$ and has derivative at most one. Hence its difference from each linear summand in absolute value is bounded by the corresponding positive part in \eqref{pure:margin}. The utility part of Theorem~\ref{thm:hereditary-mechanism} applies: the chosen curvature is smaller than the radial scale by a vanishing factor, and $\lambda H=o(d)$ (by the assumed margin and the calibrated density parameter). For each fixed positive relative radius increase, the exponential term in \eqref{eq:common-moment} tends to zero uniformly over the core. Sending that increase to zero after the asymptotic limit yields
\begin{equation}\label{pure:utility}
         \E_D\|z-z_0\|^2\le(1+o(1))d^2/\lambda^2
                    =(4+o(1))d^2s_0^2/\varepsilon^2.
\end{equation}
The inequality is the quantitative radial-moment bound just applied. The equality substitutes the noise parameter and clipping scale, whose relative slack vanishes. The expectation is conditional on an ordinary output.
\end{proof}

\subsection{The core and its probability under the two models}
Put $t=\sqrt{2\ell}$ (the chosen Gaussian exponential-moment parameter) in the mean problem and $t=1-\eta/10$ (the chosen regression exponential-moment parameter) for regression. Choose large constants $C_1,C_2$ and set $H=C_1 d\log\ell/t$ (the directional margin) and $K_1=\lceil 2H/(\eta s_0)\rceil$ (the submatrix-size cutoff). A list is in the core if it satisfies the following hereditary conditions, for every sublist index set $S$ and every assignment of signs $\sigma_i$ to its indices. Here $G_S$ denotes the matrix with rows $g_i^\top$ indexed by $S$:
\begin{align}
 &\left\|\sum_{i\in S}\sigma_i g_i\right\|\le
              (1+\eta)s_0|S|+H
                &&\text{for all $S$ and all signs $\sigma_i$},\label{pure:core1}\\
 &\|G_S\|^2\le C_2 d m_0/\eta^2
                &&\text{for all $|S|\le K_1$}.\label{pure:core2}
\end{align}
The signed sums control the clipping error. Only small submatrices enter the curvature bound, since few records can reach the clipping interval simultaneously. 
The norm cap $B$ holds by preprocessing. The all-zero list belongs to the core. To test the absolute projections, take their index set above $s_1$, choose the signs of the projections and apply Cauchy--Schwarz to \eqref{pure:core1}. Each such index uses at least $\eta s_0$ of the margin, since this is the gap between $s_1$ and the core slope. For any unit-ball direction the set of projections above $s_1$ in absolute value has size at most $H/(\eta s_0)$ by \eqref{pure:core1}, and the sum in \eqref{pure:margin} is at most $H=o(d s_0)$ (by the choices of moment parameter, margin and directional scale). The negative curvature contributed by the clipped summands on the enlarged family is bounded by
\[
   \frac{C_2 d m_0/\eta^2+k_0 B^2}{\eta s_0}=o(\kappa),
\]
since $m_0/s_0^2=O(1/\ell)$ (by the two model-specific scale definitions) and $(\eta^{-2}+k_0)/(\eta^2\ell)\to0$ (by the twelfth-root slack and cube-root deletion allowance). Only the indicated large projections and at most $k_0$ added records can contribute. The Hessian statement holds on smooth pieces, and the strong convexity follows on every line by continuity of the first derivative at the knots. Thus all the assumptions of the construction have been checked for arbitrary inputs in their respective families.

\smalltitle{The preliminary estimates.}
For each task let $\widehat{w}$ denote its preliminary estimate. Use the preceding order-optimal unrestricted pure procedures at a total cost of at most $\eta\varepsilon$ to obtain preliminary estimates. We record the small change when their privacy parameter is of order $\eta$. Let $a$ denote the preliminary output-distance scale, equal to $\sqrt{\ell}/n$ for the mean and $\ell/n$ for regression. In the shell argument take shell width $C a d/\eta$ instead of $ad$. Use the ball of the new width in the denominator. For a positive constant $c_*$ depending on the pilot budget fraction and on $\varepsilon$, the linear part of the log probability ratio on the $j$th shell is at most $-c_* C jd+O(d)$ by multiplication by the pilot budget and comparison to the new denominator, while the volume ratio is at most $(j+1)^d$. The distant plateau costs $\exp(-\Omega(\eta n)+O(d\log n))$. Hence for any prescribed $K$ we get, with failure $O(n^{-K})$,
\[
        \|\widehat{w}-\bar{X}\|\le C_K d\sqrt{\ell}/(n\eta)
        \quad\text{or}\quad
        \|\widehat{w}-w_*\|\le C_K d\ell/(n\eta).
\]
The first inequality follows from the enlarged-shell calculation for the unshrunk empirical mean; the second uses its regression counterpart and the negligible OLS-to-posterior correction. The same bounds hold within constant factors on half samples with the corresponding targets. For the location pilot omit the posterior rescaling until after the final release. All pilots can be projected to norm at most $4\sqrt d$. Allocate fixed fractions of the preliminary budget to the calls, and use independent coins.

\smalltitle{Records for the mean.}
Use $g_i=X_i-\widehat{w}$ (the pilot-centered observation), with $\widehat{w}$ the full-sample pilot. Return $\widehat{w}+z/n$ for an ordinary output and $\widehat{w}$ for $\bot$, followed by multiplication by $n/(n+1)$ and projection to the ball of radius $3\sqrt d$. Before capping and gridding, the ordinary output targets exactly $\bar{X}$ before shrinkage, since the pilot cancels the centering of the records. On the pilot success event and the usual Gaussian mean event, $\|\widehat{w}-\theta\|\le C_K(\sqrt{d/n}+d\sqrt\ell/(n\eta))$ (by the pilot error and ordinary sample-mean concentration), which vanishes at a polynomial rate.

\smalltitle{Records for regression.}
Split the indices into two fixed halves differing by at most one. Use a pilot $w_j$ fitted on the \emph{other} half for indices in half $j$, and a full-sample pilot $w_b$ as the base. Put
\[
        g_i=x_i(y_i-x_i^\top w_j)+(w_j-w_b)\quad(i\text{ in half }j).
\]
The translation $w_j-w_b$ centers both halves at the same base. Conditional on $\theta$, the raw record $(x_i,y_i)$ is independent of the opposite-half pilot $w_j$. We bound the translation separately, without conditioning on $w_b$. 
For an ordinary output return $w_b+z/n$, and for $\bot$ return $w_b$. Project to radius $3\sqrt d$. For each fixed collection of pilots both transformations of the data are recordwise, so the pilot stage and the conditional release compose with the stated costs.

With failure $O(n^{-K})$ the errors of $w_b,w_j$ from $\theta$ are $O_K(\sqrt{d/n})$. This follows from the posterior Gaussian error and the pilot bounds, since $d\le n^{1-c}$ (the standing dimensional assumption). Write $G_j'$ for the empirical design Gram divided by the size $n_j$ of half $j$. With the same probability $\|G_j'-I\|\le C_K\sqrt{d/n}$ by Gaussian singular value bounds. With the uncapped records, the identity $(X^\top X+I)w_*=X^\top y$ (by the posterior-mean formula) gives
\[
 w_b+\frac1n\sum_i g_i-w_*=
           \sum_{j=1}^2\frac{n_j}{n}(I-G_j')(w_j-w_*)+w_*/n .
\]
The two summands correspond to the fixed halves. Expand the gradients, group by half, and substitute the posterior normal equation. The sample-size weights allow the halves to differ by one record. 
This has norm $O_K(d/n+\sqrt d/n)=o(d\ell/n)$ (by divergence of the logarithmic scale and the dimension).

\smalltitle{Verification of the core events.}
In both cases the record norm cap is inactive with failure $O(n^{-K})$ by taking its constant sufficiently large. For the mean this follows from chi-square tails and the small translation. For regression, condition on $\theta$ and the opposite pilot separately for each half. The scalars $y_i-x_i^\top w_j$ in that half are centered normal with variance $1+\|\theta-w_j\|^2$. Hence the maximum absolute value is $O_K(\sqrt{\log n})$. These assertions do not condition on the full-sample pilot.

For \eqref{pure:core2}, the standard Gaussian design satisfies simultaneously for all sets of $k$ rows
\[
                \|X_S\|\le C(\sqrt d+\sqrt{k\log(en/k)})
\]
with failure $\exp(-\Omega(d))$ by the Gaussian matrix tail and a union bound. For the mean use the matrix of noises $X_i-\theta$ and account for the difference between the pilot and $\theta$ as a translation. We have $K_1=O(d\log\ell/(\eta\ell)+1)$ (by substituting the margin and moment parameters) and $K_1\log(en/K_1)=O(d/\eta^2)$ (by this size bound and comparability of the logarithmic scales) since $\log n=O(\ell)$ (by the dimensional upper bound) and $d\gg\log n$ (by the standing lower growth of dimension). The translations cost at most $o(\sqrt k)$ in operator norm and the bounded regression residuals cost a factor $O_K(\sqrt{\log n})$. This proves \eqref{pure:core2} with slack.

For \eqref{pure:core1} take a Euclidean $\eta/100$-net of the sphere of size at most $(300/\eta)^d$. Ignore the small translations at first. For the mean use the standard centered Gaussian record. In regression condition as above on the opposite pilot and $\theta$ and let $h=\theta-w_j$ (the error of the opposite-half pilot). Write $x$ and $\xi$ for the design vector and independent scalar noise of one record in that half. For any fixed unit vector $v$ its projection is
\[
                (v^\top x)(\xi+x^\top h).
\]
For every fixed opposite pilot satisfying the preceding error bound and either sign, its moment generating function at $t=1-\eta/10$ (the chosen moment parameter) is at most $C\eta^{-1/2}$ for large $n$. Indeed let $a=v^\top h$ (the projection of the pilot error). Given $Z=v^\top x$ (the projected standard Gaussian design), the second factor is $a Z$ plus an independent normal of variance $1+\|h\|^2-a^2$. The expectation is
$(1\mp2ta-t^2(1+\|h\|^2-a^2))^{-1/2}$, and $\|h\|$ is polynomially small. For the mean the moment generating function at $\sqrt{2\ell}$ equals $e^\ell$.

Use the following bound $M_t$ on either exponential moment.
\[
 M_t=\begin{cases} e^\ell&\text{mean},\\ C\eta^{-1/2}&\text{regression}.\end{cases}
\]
For each size $k$, signed subset and net direction, apply the exponential Markov inequality to the sum of projections, independently within the relevant half in regression. A union bound gives, except with probability $e^{-\Omega(d)}$ for each fixed admissible pilot in the conditional calculation, the following upper bound for every such projected sum:
\[
 \frac{k(\ell+\log(ed/k)+\log 2+\log M_t)
              +C_3 d\log\ell}{t}.
\]
The bound uses $\binom nk\le(en/k)^k$ (by the binomial-coefficient estimate) and sums over at most $n$ sizes. Since $k\log(ed/k)\le d$ (because the scalar function formed by multiplying a positive variable by the logarithm of its reciprocal scale is maximized at the scale itself), the bound is at most $(1+\eta/3)s_0 k+C_4 d\log\ell/t$ for large $n$. Pass from the net to the norm, add the two half bounds in regression, and restore the translations of size $o(\eta s_0)$ per row. This proves \eqref{pure:core1} with slack by increasing $C_1$. For each half integrate the conditional failure probability over the good opposite pilots and add the probability of a bad pilot. Take the union over halves. No independence between the resulting events is needed.

\smalltitle{Risk on typical and exceptional datasets.}
Take $K$ large. On the clean event the core assertion and \eqref{pure:utility}, followed by division by $n^2$, give a mean squared error of at most $(4+o(1))d^2s_0^2/(n^2\varepsilon^2)$ for the ordinary output. In regression use the triangle inequality in root mean square for the additional $o(d\ell/n)$ term. The posterior targets are within the projection balls on the event after including their usual norm bounds. The squared error of the pilot on this event is $O(d^2s_0^2/(n^2\eta^2))$ and its probability of use is at most $e^{-b k_0/2}$, making its contribution negligible. Off the event, bounded output and the posterior fourth moment give $O(d n^{-K/2})$. These are the sharp pure bounds. For mean estimation with $L_\delta<L_n$ (the regime where the Gaussian mean bound is sharp) use instead the efficient Gaussian upper bound in Theorem~\ref{private}. This proves the mean formula and the regression formula for $2L_\delta\ge L_n$ (the saturated regression regime) in the ideal model. Section~\ref{pure:transition} treats the remaining range.

The finite implementation in Appendix~\ref{sec:finite} spends at most $2b$ additional log privacy in the final sampling step. Its multiplicative approximation factor tends to one and its deterministic rounding errors are negligible on the scale of the radius.
\subsection{The other side of the regression transition}\label{pure:transition}
Suppose $L_\delta<\ell/2$ (the nonsaturated regression regime). In this range the lower bound has the product of two different logarithmic scales. Put
\[
      a=\sqrt{2(\ell-L_\delta)},\qquad v=\sqrt{2L_\delta},
       \qquad s_0=av,\qquad
          \omega=\eta+(\ell/d)^{1/4}.
\]
The residual cutoff $a$ and projection cutoff $v$ implement the allocation from Section~\ref{sec:approach}, this time without the lower-bound margins. The additional term in $\omega$ leaves room for simultaneous concentration of the design norms. 
Then $a\ge v$ (by the two threshold definitions in this regime), both are of order $\sqrt\ell$, and $\omega=o(1)$ (by the slack definition and the assumed growth of dimension). We give a modification of the preceding construction attaining
\[
                  (4+o(1))\,d^2a^2v^2/(n^2\varepsilon^2).
\]
Throughout this modification take
\[
 s_1=(1+20\omega)s_0,\quad s=(1+40\omega)s_0,\quad
 \lambda=\frac{(1-10\eta)\varepsilon}{2s},\qquad
                  \kappa=d/\lambda .
\]
Here the quadratic part of the potential reaches exactly the radial scale. This larger curvature lets us control the privacy loss of translating the output. 
Keep the pilots and the regression records. Classify a record as light if its absolute residual $|y_i-x_i^\top w_j|$ is at most $a$. Cap each light record at norm $(1+2\omega)\sqrt d\,a$ and use the previous cap $B$ on the rest. Let $b_D$ be the sum of the capped light records and $D_h$ be the list in which each light record is replaced by a zero and every other record retains its capped vector. In the sharp mechanism use $D_h$ for the core, the extension, the integral estimate and the symbol probability. Translate each nonsymbol output by $b_D$ before the final division by $n$. This is equivalent to adding the linear function $b_D^\top u$ to $F_{D_h}$. It leaves the integrals unchanged.

For the heavy core use \eqref{pure:core1}--\eqref{pure:core2} with the new $s_0$, replacing $(1+\eta)$ by $(1+10\omega)$, and take
\[
 t=(1-\eta/10)v/a,\qquad H=C_1d\log\ell/t,\qquad
                      K_1=\lceil 2H/(\eta s_0)\rceil .
\]
The ratio $v/a$ in the exponential moment will compensate for the probability of a heavy residual. The margin $H$ pays for the directional net and the new $K_1$ still bounds the number of rows entering the clipping region, since the gap between the slope and $s_1$ is now $10\omega s_0$. 
Here $t$ is bounded below by a fixed positive constant. The earlier Hessian bound is now $O(d(\eta^{-2}+k_0)/\eta)=o(\eta\kappa)$ (by substituting the parameter powers and the critical curvature) since $\kappa\asymp d\ell$ (by the definition of the density parameter and product scale). It follows that all extended functions are strongly convex with parameter $\kappa'=(1-\eta)\kappa$ (the retained strong-convexity parameter after the Hessian error bound), for large $n$. The comparison \eqref{pure:zn} still holds for $D_h$ by \eqref{pure:fisher}, so the subprobability normalization and symbol bounds still apply.

\smalltitle{Privacy of the translation.}
The law of the gradient under the normalized density of $f=f_{D_h}$ (the heavy-record conjugate under discussion) satisfies, for every fixed unit vector $w$ and $r\ge0$ (the nonnegative moment-generating-function argument),
\begin{equation}\label{pure:mgf}
             \E\exp(r w^\top\nabla f)\le
                       \exp(r^2/(2\lambda\kappa')).
\end{equation}
Indeed integrate the derivative along $w$ of $\exp(r w^\top\nabla f-\lambda f)$. The same one-dimensional justification as for \eqref{pure:fisher} applies, since the gradient is bounded. Along almost every line parallel to $w$,
\[
0\le w^\top\nabla^2 f\,w\le1/\kappa'.
\]
The first inequality follows from convexity; the second follows from the Lipschitz bound on the conjugate gradient. Dividing the integrated identity by the normalizer therefore bounds the derivative of the log moment-generating function by $r/(\lambda\kappa')$. Integrating from zero proves \eqref{pure:mgf}.

Consider any ordered neighboring pair, and let $j$ be the number of light records among the two possible versions of the modified record, so $0\le j\le2$ (the count is nonnegative and at most two because a replacement has two record versions). The pointwise change in the heavy part of the conjugate is at most $(2-j)s$. For $j=1$ (the case with one light record version) this uses \eqref{pure:increment} with a zero record. More precisely the extended score is unchanged upon inserting a zero into a list, since the core conditions are invariant under insertion of a zero and the deletion rule is unchanged. This also follows directly by adding a zero to a maximizing sublist. Write $h$ for the difference of the two light sums, taking the light sum at the first input minus the one at the second. Then $\|h\|\le j(1+2\omega)\sqrt d\,a$ (by the triangle inequality and the light-record cap). Under a nonsymbol output let $z$ be the unshifted sample at the first input. In the log density ratio the potential difference is the second conjugate at $z+h$ minus the first at $z$. Compare the two conjugates at $z+h$, at cost at most $(2-j)s$, then use the first conjugate for the shift from $z$ to $z+h$. Its gradient is the one controlled under the sampling law. By gradient Lipschitzness the shift costs at most
\[
                  h^\top\nabla f(z)+\frac{\|h\|^2}{2\kappa'}.
\]
If $h$ vanishes there is no shift cost. Otherwise set $T=j(1+10\omega)av$ for the linear-term threshold. Apply \eqref{pure:mgf} along $h/\|h\|$ at moment argument $\lambda\kappa^\prime T/\|h\|$. The Chernoff exponent $\lambda\kappa^\prime T^2/(2\|h\|^2)$ is at least
\[
      (1-\eta)\frac{(1+10\omega)^2}{(1+2\omega)^2}\,v^2/2
                    \ \ge\ L_\delta+\log 4
\]
by the light cap and $\lambda\kappa^\prime=(1-\eta)d$ from the critical curvature choice. For the last inequality use $v^2/2=L_\delta$ by definition. The prefactor of this logarithm is at least $1+10\omega$ for small enough $\omega$ since $\eta$ is at most $\omega$. The resulting surplus diverges by the slack definition and the inverse-polynomial privacy range. Thus the probability of exceeding $T$ is at most $\delta/4$. The quadratic term is $O_\varepsilon(1)=o(\omega s_0)$ (by the diverging product scale and the chosen slack). Thus except with probability $\delta/4$ the full increase is at most $2s$. For $j=0$ (the case without a light record version) there is no translation. Including the change in $a_D$ and $\widehat{Z}_D$ for the heavy lists gives the previous log ratio bound $\varepsilon'+3b$ off this exceptional set. Integrating over any event gives the ordered approximate privacy inequality. The symbol continues to obey pure privacy. All comparisons hold for arbitrary inputs and fixed pilot values.

\smalltitle{Probability of the heavy core.}
On the preceding clean event the light cap is inactive, since all $\|x_i\|\le(1+\omega)\sqrt d$ (by simultaneous Gaussian norm concentration at the stated slack) except with failure $O(n^{-K})$ since $\omega^2 d\gg\log n$ (by the fourth-root term in the slack and the dimension assumption), and the translations from the pilots are polynomially small. The heavy cap and \eqref{pure:core2} follow as before, using that replacing some rows by zero only decreases the design norm. To verify \eqref{pure:core1}, within one half condition on the opposite pilot and $\theta$ and put $h_0=\theta-w_j$ (the opposite-half pilot error). Define $r_i=\xi_i+x_i^\top h_0$ (the unrounded residual in the relevant half). For any unit vector $w$ and either choice of sign,
\[
  \log\E\left[\one_{\{|r_i|>a\}}
                  \exp(\pm t r_i w^\top x_i)\right]
             \le -(a^2-v^2)/2+O(\log\ell).
\]
The indicator inequality selects heavy residuals; the expectation inequality follows by Gaussian conditioning and the tail integral computed next. Conditional on $r_i$, the Gaussian $w^\top x_i$ has mean $r_i w^\top h_0/(1+\|h_0\|^2)$ and variance at most one. Integrating against the density of $r_i$ bounds the expectation by a Gaussian tail integral with a positive coefficient $q$, namely
$C\int_a^\infty \exp(-q r^2/2)\,\dd r$ with
$q\ge 1-t^2-O(\|h_0\|)\ge1-v^2/a^2$ (the first inequality is Gaussian conditioning; the second follows from the moment-parameter slack and the polynomially vanishing pilot error) and $q\ge\eta/10$ (using that $v/a$ is at most one in the bound for $1-t^2$), since $\|h_0\|$ is polynomially small. Use the elementary bound $Cq^{-1/2}\exp(-q a^2/2)$ for this integral.

For a signed subset, require all its indices to be heavy in the exponential Markov bound. This gives the displayed truncated expectation to the power $k$ by conditional independence. The same union and net as before give the desired directional bound on all such subsets, since
\[
       \ell-(a^2-v^2)/2=v^2,\qquad v^2/t=av/(1-\eta/10).
\]
The identity $a^2+v^2=2\ell$ from the two cutoff definitions gives the first simplification. Substituting $t$ gives the second. 
Terms $O(\log\ell)$ in the log expectation cost $o(\omega s_0)$ per row. The small translations are then restored. A subset using zeros only gets a larger right side, so the core conditions hold for $D_h$.

\smalltitle{The critical curvature and utility.}

On the heavy core, the signed-subset bound limits the total clipping error to $H=o(ds_0)$. Conditional on the pilot values and the data, translating by the light sum moves the center by exactly the same vector as the output.
Apply the utility part of Theorem~\ref{thm:hereditary-mechanism} to the heavy list and then translate its output by the light-record sum. Translation does not change its distance from the translated target. Here $\lambda\kappa=d$ (the critical-curvature choice), the retained curvature is $\kappa'$, and $\lambda H=o(d)$ (by the verified directional margin). For each fixed positive relative radius increase, the exponent in \eqref{eq:common-moment} tends to negative infinity linearly in dimension. Letting that increase tend to zero after the asymptotic limit gives \eqref{pure:utility}. This invocation uses only the theorem's ordinary-output utility calculation; the additional privacy cost of translation is the likelihood-ratio calculation above. The pilot fallback, bias and final projection are handled exactly as for the pure upper bound.

The finite implementation uses the same multiplicative probability approximation as the pure mechanism, now on the final translated cells. Section~\ref{sec:parameters} verifies the resulting budgets. This completes both upper bounds of Theorem~\ref{pure:thm}.
\subsection{Compatibility of the parameter choices}\label{sec:parameters}
We collect the constraints that determine the preceding choices. All assertions in this subsection concern sufficiently large sample sizes, with the privacy parameter and the dimensional exponent fixed as in the main theorem. The logarithmic scale $\ell$ is comparable to $\log n$, because the sample-to-dimension ratio is polynomial in the sample size. The smaller scale $L$ is also comparable to $\log n$, including pure privacy. Consequently the subtracted iterated logarithms leave every reflection threshold positive.

\paragraph{Checking all three applications.}
Table~\ref{tab:calibration} lists the inputs to Theorem~\ref{thm:hereditary-mechanism}. Conditional on the pilots, the finite record universe consists of the dyadic vectors of norm at most $B$ at the chosen precision. Cap and round each transformed record independently of the other records. For the last column, replace light contributions by zeros in the list to which the theorem applies. Keep their rounded sum for the translation. In every column the core consists of the signed-subset and small-submatrix tests \eqref{pure:core1}--\eqref{pure:core2}, with the corresponding slope shown below. Its enlargement permits at most $k_0$ deletions. The clipping function is odd, agrees with the identity through $s_1$, and has linearly decreasing derivative on the positive interval from $s_1$ to $s$.

\begin{table}[H]
\centering
\caption{Parameters for the three uses of the common mechanism. The last column applies only when $2L_\delta<\ell$ and uses the split $a,v$ from Section~\ref{pure:transition}. The middle column also covers the saturated approximate-private range.}
\label{tab:calibration}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lccc@{}}
\toprule
 & Location & Regression & Heavy records\\
\midrule
Record & Centered vector & Corrected gradient & Gradient or zero\\
Cap $B$ & $C\sqrt d$ & $C\sqrt{d\log n}$ & $C\sqrt{d\log n}$\\
Scale $s_0$ & $\sqrt{2\ell}$ & $\ell$ & $av$\\
Moment parameter $t$ & $\sqrt{2\ell}$ & $1-\eta/10$ & $(1-\eta/10)v/a$\\
Core slope divided by $s_0$ & $1+\eta$ & $1+\eta$ & $1+10\omega$\\
$s_1/s_0$ & $1+2\eta$ & $1+2\eta$ & $1+20\omega$\\
$s/s_0$ & $1+4\eta$ & $1+4\eta$ & $1+40\omega$\\
Regularizer $\kappa$ & $\eta d s_0$ & $\eta d s_0$ & $d/\lambda$\\
Strong convexity $\mu$ & $\kappa/2$ & $\kappa/2$ & $(1-\eta)\kappa$\\
\bottomrule
\end{tabular}
\end{table}

In all columns $\lambda=\varepsilon'/(2s)$ allocates $\varepsilon'=(1-10\eta)\varepsilon$ to pointwise score sensitivity. The remaining conditions are
\[
 \frac{\lambda\kappa}{d}=
 \begin{cases}
  \eta\varepsilon' s_0/(2s)&\text{first two columns},\\
  1&\text{last column},
 \end{cases}
 \qquad
 e^{\lambda s} B\sqrt{\lambda/\mu}
 \le C_\varepsilon(\eta\ell)^{-1/2}=o(b).
\]
Substitution gives a curvature ratio at most one in every case for large $n$. For the second bound, use $B^2=O(ds_0^2/\ell)$ from the record caps, $\lambda=O_\varepsilon(1/s_0)$ from calibration and $\mu=\Omega_\varepsilon(\eta d s_0)$ from the retained curvatures. The final comparison follows from $b=\eta\varepsilon/4$ and $\eta=\ell^{-1/12}$. Moreover
\[
 e^{-bk_0/2}=\exp\{-\Theta_\varepsilon(\ell^{1/4})\}
    =o(b)\le 1-e^{-b}
\]
for sufficiently large $n$, since the exponential beats every inverse power of $\ell$ and $1-e^{-b}\sim b$ by Taylor expansion at zero. This verifies both conditions in \eqref{eq:common-privacy-conditions}. The common bound on the clipping error is $H=C_1d\log\ell/t$. As $ts_0$ is comparable to $\ell$, the exponent $\lambda H$ is $o(d)$, and the common radial scale $d/\lambda$ is asymptotic to $2ds_0/\varepsilon$. Dividing by $n$ and accounting for the negligible centering errors gives the three required radii.
For the pure construction, the slack $\eta$ and deletion allowance $k_0$ satisfy
\[
\frac{\eta^{-2}+k_0}{\eta^2\ell}=O(\ell^{-1/2}),\qquad
\frac{1}{\sqrt{\eta\ell}}=\ell^{-11/24}=o(\eta).
\]
The first relation substitutes the twelfth-root slack and cube-root deletion allowance. The second substitutes the same slack exactly; the final relation compares its exponent with the twelfth-root decay. The first estimate makes the negative Hessian negligible relative to the retained curvature; the second makes the normalizer cost smaller than the reserved budget. 

In the nonsaturated regression range, the product scale $s_0$ remains comparable to $\ell$. The additional slack $\omega$ tends to zero because dimension grows faster than the logarithmic scale. Moreover,
\[
\omega^2d\ge\sqrt{\ell d}\gg\log n,\qquad
\omega L_\delta\ge\eta L_\delta\longrightarrow\infty.
\]
The first inequality keeps the fourth-root term of the slack; the growth comparison uses the standing dimension assumption. The second inequality keeps its $\eta$ term, and the divergence uses the inverse-polynomial upper bound on the additive privacy parameter. Thus simultaneous design norm concentration and the extra translation-tail margin hold at the same choices. The earlier Hessian ratio also vanishes after division by the stronger retained curvature.

\paragraph{Privacy accounting.}
The pilots together spend at most $\eta\varepsilon$. Conditional on their outputs, the common mechanism on the capped list, including the fallback symbol, has pure privacy cost $2\lambda s+3b$. The three copies of $b$ cover the normalizing envelope and the acceptance factor, with the symbol comparison already included. In the last column, the moment bound \eqref{pure:mgf} pays for translation within the same pointwise allowance $2\lambda s$ outside an exceptional set of probability at most $\delta/4$. This probability bound is conditional on an ordinary output and hence is also an upper bound on its unconditional contribution. We do not release the unshifted sample or the light sum separately. Multiplicative approximation of the final output probabilities costs at most $2b$ in log ratios. Thus
\[
\eta\varepsilon+\varepsilon'+5b
=(1-31\eta/4)\varepsilon<\varepsilon.
\]

The equality substitutes the three budgets, and the strict inequality follows from positivity of both slack and multiplicative privacy parameter. In the translated case, applying the ordered privacy inequality to the discretized ideal mechanism and allowing another factor $e^b$ on each side increases the additive term to at most $e^b\delta/4<\delta$ for large $n$ since $b$ tends to zero. No such term is needed under pure privacy. The recordwise input transformations and final deterministic projections preserve privacy on every dataset.
\subsection{Computational resources}\label{sec:computation}
The efficient bounds estimate the same posterior means and use the same expected excess risk as the unrestricted bounds. Their computational claims do not use a hardness assumption. Appendix~\ref{sec:finite} gives explicit polynomial bit bounds for the two efficient mechanisms and the finite implementation of the remaining mechanisms. We distinguish real arithmetic from the finite-bit implementation because pure privacy does not permit an unaccounted total-variation error.

In a real-arithmetic model that charges vector-coordinate arithmetic, square roots, logarithms, integer rounding and scalar noise generation as elementary operations, Algorithm~\ref{alg:mean} takes $O(nd)$ operations: two passes compute the pilot and the clipped average. Algorithm~\ref{alg:reg} takes $O(nd+d\log n)$ operations: the disjoint pilot batches contain at most half the data in total, the correction makes one further full pass, and each of the logarithmically many iterates uses a vector perturbation. These are operation counts, not claims that an exact continuous random variable has a finite-bit representation.

For the unrestricted construction, let $Q$ be the cardinality of the finite record universe after preprocessing. Enumerating full ordered lists uses $Q^n$ possibilities, by independent choice of each record. For any such list, enumerating its sublists uses at most $2^n$ index subsets, by their binary membership choices. Membership tests also enumerate the signed subsets in the core conditions. The normalizing integrals and bounded output-cell probabilities are computable to any specified precision using the explicit compact-domain bounds and tail control in the implementation argument. No polynomial bound on that enumeration or integration is asserted. In particular, a large finite search is an existence implementation, not an efficient sampler for the sharp unrestricted law. The pure-private version uses multiplicative probability approximation with reserved privacy slack; an additive sampling error alone would not establish pure privacy.

\section{Confidence, computation, and open questions}\label{sec:questions}
The leading-risk formulas also determine constant-confidence error radii. They do not, by themselves, determine probabilities that vanish polynomially or exponentially with the dimension.
\begin{cor}[Fixed-confidence radius]\label{cor:quantile}
Fix a failure probability $\beta$ strictly between zero and one. In either model, let $Q_\beta$ be the infimum over private mechanisms of the smallest radius whose exceedance probability is at most $\beta$. Let $R_{\mathrm{lead}}$ be the leading expected excess-risk expression in Theorem~\ref{pure:thm}. Then
\[
Q_\beta=(1+o(1))\sqrt{R_{\mathrm{lead}}}.
\]
This follows from the uniform lower-tail obstruction and concentration of the upper-bound mechanisms, as proved next.
\end{cor}
\begin{proof}
Fix a positive constant $\gamma$ smaller than one. Proposition~\ref{prop:twomodels}, applied with a smaller fractional deficit if necessary and undoing the negligible location rescaling, ensures uniformly over mechanisms that the probability of error norm below the factor $1-\gamma$ of the asserted radius tends to zero. This excludes smaller asymptotic quantiles for fixed $\beta$. For the pure upper constructions, the gamma comparison makes the probability above the factor $1+\gamma$ tend to zero. The same conclusion follows for the quadratic-to-linear radial density in approximate-private regression. The bad-data event and fallback symbol each have probability tending to zero, while the posterior-target bias is negligible relative to the radius. In the efficient mean regime, the norm of the isotropic Gaussian perturbation concentrates around its root mean square because the dimension diverges; clipping and pilot failures have vanishing probability. Each regime therefore has a mechanism achieving the upper quantile. Letting $\gamma$ decrease after the asymptotic limit proves the assertion.
\end{proof}

\begin{cor}[Failure probabilities above the inverse-polynomial scale]\label{cor:subpoly}
Suppose the prescribed failure probability $\beta_n$ tends to zero and $\log(1/\beta_n)=o(\log n)$. In either model, with the notation of Corollary~\ref{cor:quantile},
\[
 Q_{\beta_n}=(1+o(1))\sqrt{R_{\mathrm{lead}}}.
\]
This guarantee holds simultaneously with the sharp expected risk for a mechanism chosen for the prescribed sequence. Its implementation may use the prescribed confidence level as an input.
\end{cor}
\begin{proof}
The lower bound follows by monotonicity from any fixed confidence. In the location range attained by Algorithm~\ref{alg:mean}, the stronger Corollary~\ref{cor:polynomial-confidence} below applies. For the other upper bounds we enlarge the deletion allowance while controlling the loss of curvature.

Let $q_n$ denote $\log(1/\beta_n)$. Write $\eta_0=\ell^{-1/12}$ for the default slack. Keep the submatrix bound in \eqref{pure:core2} at $C_2dm_0/\eta_0^2$ in both the ordinary and the heavy core. For all other uses of the slack, including the cutoff $K_1$, use the new parameters
\[
 \eta=\max\{\ell^{-1/12},(q_n/\ell)^{1/5}\},\qquad
 k_0=\lceil\ell\eta^3\rceil .
\]
The slack vanishes because $q_n=o(\ell)$ by the hypothesis on confidence and comparability of $\ell$ to $\log n$. In each model $ts_0$ is of order $\ell$, so
\[
 K_1=O\!\left(\frac{d\log\ell}{\eta_0\ell}+1\right),
 \qquad K_1\log(en/K_1)=O(d/\eta_0^2).
\]
The first bound uses $\eta\ge\eta_0$ in the cutoff. The second follows from $\log n=O(\ell)$, $\eta_0\log\ell=o(1)$ and $d\gg\log n$. Thus the same Gaussian union bound proves the retained submatrix estimate, also after zeroing the light rows. To control the curvature contribution of this estimate and the added records, observe that
\[
 \frac{\eta_0^{-2}+k_0}{\eta^2\ell}
 \le \frac1{\eta_0^4\ell}+\eta+\frac1{\eta^2\ell}=o(1).
\]
The inequality uses the ceiling bound and each term vanishes by the lower bound on $\eta$ and its convergence to zero. This is precisely the ratio used to retain half the curvature in the first two columns of Table~\ref{tab:calibration} and at least $(1-\eta)\kappa$ in the last. Increasing $\eta$ preserves the normalizer inequality, the slack for the net and the pilot estimates. In particular the bound $O(\log\ell/\ell)$ on the relative clipping error remains uniform. With the stated exception for the submatrix bound, recompute the dependent parameters with the new slack, including the pilot budgets, clipping thresholds, curvatures, net, deletion enlargement, normalization and discretization tolerances. The estimates apply along each prescribed sequence $\beta_n$, uniformly over the allowed $\delta$. No common rate over all sequences $\beta_n$ is needed.

The core fallback exponent now satisfies
\[
 bk_0/2\ \ge\ (\varepsilon/8)\ell\eta^4,\qquad
 \ell\eta^4\ge \ell^{2/3},\qquad
 \ell\eta^4/q_n\ge(\ell/q_n)^{1/5}.
\]
The first estimate uses the deletion allowance and $b=\eta\varepsilon/4$. The other two use the respective terms in the maximum. Thus fallback has probability $o(\beta_n)$ and still contributes negligible expected risk even after multiplication by the pilot's squared relative error $O(\eta^{-2})$. The bad-data and pilot failures have probability $O(n^{-K})=o(\beta_n)$ by the subpolynomial confidence hypothesis, for any fixed sufficiently large $K$.

For any fixed positive fractional radius increase, \eqref{eq:common-tail} bounds the remaining conditional failure by $\exp(-\Omega(d))$, since $\lambda H=o(d)$ by the clipping margin and noise calibration. This is $o(\beta_n)$ as $d$ dominates $\log n$. The same comparisons hold after translation and the negligible centering error, reducing the fixed radius increase by half if necessary. Appendix~\ref{app:confidence-budget} separates these utility failures from the privacy-loss exceptional event used for regression translation and specifies approximation tolerances. In particular, translation adds no new utility failure on the clean event. Summing all failures and then letting the fixed increase decrease to zero proves the quantile assertion. The moment estimate \eqref{eq:common-moment} and the same pilot and exceptional-event bounds preserve the expected risk.
\end{proof}
\begin{cor}[Polynomially small failure for efficient mean estimation]\label{cor:polynomial-confidence}
Fix a positive constant $K$ and take failure probability $\beta=n^{-K}$, the prescribed inverse-polynomial level. In the mean model, suppose in addition that $L_\delta$ has logarithmic order and
\[
L_\delta\le(1+o(1))L_n.
\]
This inequality is the regime in which the efficient Gaussian mechanism matches the unrestricted scale. Write $Q^{\mathrm{mean}}_\beta$ for the optimal quantile from Corollary~\ref{cor:quantile} in the mean model. Then
\[
Q^{\mathrm{mean}}_\beta
=(1+o(1))\frac{\sqrt8\,d\sqrt{\min\{L_n,L_\delta\}}}{n\varepsilon}.
\]
The equality follows from the fixed-confidence lower bound and a quantitative upper-tail analysis of the efficient mechanism, given below. For fixed positive rational $\varepsilon$ and polynomial-bit privacy parameters, the mechanism runs in polynomial time as in Theorem~\ref{private}. Its constants may depend on $K$ and the fixed parameters.
\end{cor}
\begin{proof}
For all sufficiently large sample sizes, the prescribed failure probability is smaller than any chosen fixed failure probability. Its optimal quantile is therefore at least that fixed-confidence quantile, by monotonicity. Corollary~\ref{cor:quantile} gives the required lower bound; no stronger lower-tail estimate is needed for this implication.

For the upper bound use Algorithm~\ref{alg:mean}, taking the constants in its preliminary and clean-data estimates large enough that their combined failure probability is at most one quarter of $\beta$. The clipping-radius slack dominates the resulting fixed-$K$ deviations under the standing dimension assumptions. Let $G$ be a standard Gaussian vector in dimension $d$, and set $t=\log(4/\beta)$, the Gaussian-tail exponent reserved for the final noise. Its norm satisfies
\[
\Pr\{\|G\|>\sqrt d+\sqrt{2t}\}\le e^{-t}=\beta/4.
\]
The event inequality defines the Gaussian norm tail. The probability inequality is Gaussian concentration for the Euclidean norm using its mean bound by $\sqrt d$; the equality substitutes the chosen exponent. Since $d$ grows faster than $\log n$, the second summand in the radius is negligible relative to the first. Thus the final perturbation has norm at most its root mean square times a factor tending to one, with the required probability. Projection cannot increase error when the posterior target is in the output ball. The grid error is negligible relative to the asserted radius.

Approximate the complete finite noise kernel in total variation to at most
\[
\xi_K=\frac{\delta n^{-(K+20)}}{1+e^\varepsilon}.
\]
This equality specifies the probability-discretization tolerance for the present confidence level. It fits within the unused privacy budget and is smaller than one quarter of $\beta$ for sufficiently large sample sizes. The scalar probability computations require a number of precision bits of logarithmic order with a constant depending on $K$; the existing polynomial grid suffices. Coupling with the ideal mechanism adds at most this tolerance to the failure probability. The ideal Gaussian perturbation has root mean squared norm $\sqrt d\,\sigma$, which has the asserted leading constant by the variance calculation in Theorem~\ref{private}. Combining the three failure contributions proves the upper bound.
\end{proof}

The same computation gives the efficient mean upper quantile with $L_\delta$ replacing $L$ throughout the inverse-polynomial additive range. Outside the sharp regime we make no claim on its leading constant relative to unrestricted mechanisms.
\paragraph{The scalar role of a mean prior.}
Let $\tau$ be a specified positive prior scale. For the centered Gaussian location prior with covariance $\tau^2I_d$, let $a_\tau$ denote its posterior shrinkage factor. Conjugacy gives
\[
a_\tau=\frac{n}{n+\tau^{-2}},\qquad \E[\theta\mid X]=a_\tau\bar{X}.
\]
The prior contributes precision $\tau^{-2}$ and the sample contributes $n$, giving the displayed linear shrinkage. Scaling a mechanism's output by this known positive factor, or its reciprocal, preserves privacy. Under this same prior-induced data law, let $A$ and $M$ range over private vector-valued mechanisms. Then
\[
\inf_{A\ \mathrm{private}}\E\|A-a_\tau\bar{X}\|^2
=a_\tau^2\inf_{M\ \mathrm{private}}\E\|M-\bar{X}\|^2.
\]
The equality follows from the bijection between mechanisms under output scaling and homogeneity of squared norm. This identity is not a uniform sharp-risk theorem for varying prior scales: that would also require uniform control of empirical-mean approximation under the changing law.

\subsection{A fixed-confidence computational comparison}\label{sec:barrier}
The formal result of Chen, Ding, Majid, and McKelvie~\cite[Theorem~5.2]{cdmm} concerns the same posterior target and pure replacement privacy as the location model here. It states a reduction to a distinguishing problem described as low-degree hard. The implication below uses its notion of polynomial time for the Gaussian experiments. It assumes no conversion from access to real Gaussian samples to a Turing machine receiving rounded records. A lower bound against \emph{all} polynomial-time estimators would additionally require computational hardness of that problem. Low-degree evidence alone does not establish such hardness, as discussed in their Section~4.2.

\begin{prop}[Consequence of the stated reduction in~\cite{cdmm}]\label{prop:formal}
Suppose that the reduction of~\cite[Theorem~5.2]{cdmm} holds for the following parameter sequence in its polynomial-time model. In addition to our standing assumptions, suppose
\[
 \delta=0,\qquad d^4 L_n^2=o(n\varepsilon^2).
\]
These conditions impose pure privacy and a restriction on dimension. A polynomial-time mechanism achieving expected location excess risk $O(d^2L_n/(n\varepsilon)^2)$ would give a polynomial-time distinguisher for the corresponding problem in that theorem.
\end{prop}
\begin{proof}
Fix a failure level $\beta$ strictly between zero and $1/12$, and let $C_0$ be a positive constant in the assumed risk upper bound. By Markov's inequality for squared error, the estimator has Euclidean error at most
\[
 \alpha=\sqrt{C_0/\beta}\,\frac{d\sqrt{L_n}}{n\varepsilon}
\]
with probability at least $1-\beta$, jointly over the prior, data and algorithm. In Definition~5.1 of~\cite{cdmm}, take prior covariance $I_d$ and unit observation noise. This gives exactly our posterior mean and prior standard deviation one. Thus the required upper bound $\sqrt{2\pi}/63$ on $\alpha$ holds eventually since $\alpha$ vanishes. The dimension is eventually greater than two, and replacement adjacency agrees with their Definition~4.1. Their reformulation in terms of the empirical mean multiplies both the output and its accuracy by $(n+1)/n$. This computable factor does not affect the little-oh condition below. With the fixed failure level, the smaller of $d$ and $\log(1/\beta)$ is eventually a positive constant. The sample-size condition of their formal theorem reduces to
\[
 n\alpha^{4/3}\varepsilon^{2/3}
  =(C_0/\beta)^{2/3}
    \left(\frac{d^4L_n^2}{n\varepsilon^2}\right)^{1/3}
  =o(1).
\]
The first equality substitutes the Markov radius and the second uses the dimension restriction. This proves the implication under the stated reduction. For example, dimension $\lceil(\log n)^2\rceil$ satisfies all the restrictions for any fixed admissible exponent $c$.
\end{proof}

The supporting mixture calculation needs a separate hypothesis check. Appendix~\ref{app:mixture} shows that the required sample-count condition for the cited low-degree lemma fails under this substitution. It also separates a diverging degree-eight moment ratio from actual testing advantage: a maximum-norm test succeeds when rare draws have probability bounded below, whereas the two sample laws become indistinguishable in total variation when that probability vanishes. Passing to subsequences makes the alternatives exhaustive.

Consequently the formal substitution by itself does not justify a computational separation for the unit-prior problem. Establishing such a separation would require additional evidence or a different reduction. We use no hardness assumption in the statistical results. The implication above is confined to the computational model of the cited reduction and to pure privacy. For regression, the proof of~\cite[Theorem~6.4]{cdmm} invokes their Lemma~6.24, whose prior variance is $\Theta(1/n)$. That reduction does not establish a lower bound for regression with the unit prior studied here.

\subsection{Open questions}
Can polynomial-time procedures achieve the optimal leading constants for pure location privacy and across the regression transition? The exhaustive normalization in Section~\ref{pure:main} leaves both problems open. A second question concerns inverse-polynomial failure outside Corollary~\ref{cor:polynomial-confidence}. The original deletion allowance gives fallback probability bounded by $\exp\{-\Theta((\log n)^{1/4})\}$ on typical datasets. Corollary~\ref{cor:subpoly} improves this bound. To certify inverse-polynomial failure by the same fallback estimate would require $bk_0=\Omega(\ell)$ since $\ell$ is comparable to $\log n$. With $b=\eta\varepsilon/4$ as in the construction this forces $k_0=\Omega_\varepsilon(\ell/\eta)$ by division. The contribution of the added records in our curvature estimate would then have ratio $k_0/(\eta^2\ell)=\Omega_\varepsilon(\eta^{-3})$ by substitution, whereas the proof needs a vanishing ratio. This is a limitation of the estimate. Conditional radial concentration alone cannot provide the unconditional guarantee.

\paragraph{Prior and covariance geometry.}
Regression shrinkage is matrix-valued and design-dependent. A varying prior, anisotropic design, or prediction loss needs new control of the reflection displacement and the output geometry. We leave these sharp constants open, including noncommuting prior and design covariances.
\paragraph{Other targets and models.}
Lemma~\ref{lem:general-reflection} applies whenever its measure-preserving record involution and output event are available. A sharp non-Gaussian application also needs uniform tail estimates and a matching private mechanism; none is asserted here. Joint contamination and privacy, release of the complete regression posterior including covariance, and sharp bounds under other privacy profiles are separate problems requiring a specified target and loss.

\appendix
\section{Failure accounting for subpolynomial confidence}\label{app:confidence-budget}
We detail the upper-bound proof of Corollary~\ref{cor:subpoly}. Keep its prescribed $\beta_n$, logarithm $q_n$, default slack $\eta_0$, enlarged slack $\eta$, and deletion allowance $k_0$. Fix a positive relative radius margin $\gamma$, and let $c_\gamma$ be a positive constant small enough for the conditional radial-tail estimate. Let $K$ be a sufficiently large fixed exponent in the clean-data and pilot estimates. Table~\ref{tab:failure-budget} bounds each utility contribution for the unrestricted constructions. Events may overlap; only a union bound is used.
\begin{table}[htbp]
\centering
\caption{Failure contributions in Corollary~\ref{cor:subpoly}. Every nonzero entry is smaller than the prescribed failure probability by a vanishing factor; the text verifies the comparisons.}
\label{tab:failure-budget}
\begin{tabular}{@{}p{.32\textwidth}p{.58\textwidth}@{}}
\toprule
Contribution & Probability bound or treatment\\
\midrule
Hereditary core and inactive caps & $O(n^{-K})+\exp(-\Omega(d))$ jointly with pilot success\\
Preliminary estimation & $O(n^{-K})$\\
Fallback symbol on the core & $\exp\{-\varepsilon\ell\eta^4/8\}$\\
Ordinary-output radial tail & $\exp(-c_\gamma d)$ at fixed relative margin\\
Regression translation & No additional utility event; the deterministic bias is absorbed by the radius margin\\
Finite probability approximation & $O(\beta_n^2)$ under the tolerance chosen below\\
\bottomrule
\end{tabular}
\end{table}

For the first two rows, division by the target probability gives
\[
 n^{-K}/\beta_n=\exp(-K\log n+q_n)=o(1),\qquad
 e^{-c_\gamma d}/\beta_n=\exp(-c_\gamma d+q_n)=o(1).
\]
The first equality substitutes the logarithm of reciprocal confidence, and the second uses its sublogarithmic growth. The third equality makes the same substitution for the dimension-exponential term; the fourth also uses that dimension grows faster than the sample-size logarithm. The same argument applies to the exponential term in the core bound and proves the fourth row.

Set $E_n=\ell\eta^4$, the lower scale of the fallback exponent. The parameter choice gives $E_n\ge\ell^{2/3}$ and $E_n/q_n\to\infty$, by the two inequalities in the proof of Corollary~\ref{cor:subpoly}. Consequently
\[
 \frac{e^{-\varepsilon E_n/8}}{\beta_n}
 =\exp(q_n-\varepsilon E_n/8)=o(1),\qquad
 \eta^{-2}e^{-\varepsilon E_n/8}
 \le\ell^{1/6}e^{-\varepsilon\ell^{2/3}/8}=o(1).
\]
The first equality substitutes confidence, and the following limit uses the divergence of the exponent relative to $q_n$. The inequality uses the lower bounds on $\eta$ and $E_n$; the final limit follows because the exponential dominates the polynomial factor. On the pilot success event its squared error is at most a constant times the leading risk divided by $\eta^2$. Thus the second comparison proves that fallback preserves sharp expected risk as well as confidence. Off the clean event the fourth-moment argument gives $O(d n^{-K/2})$, negligible relative to the leading risk for a sufficiently large fixed $K$.

In regression, the light-record translation moves the output and its target sum by the same vector. The remaining posterior-target bias is of smaller order than the leading radius on the clean event. The event charged at most $\delta/4$ in the likelihood-ratio argument proves privacy; it is not an additional error event and must not be added to the utility budget. This distinction matters when confidence is much higher than the additive privacy parameter.

For finite unrestricted sampling, take the multiplicative probability tolerance for each of the fixed number of pilot and final kernels to be at most
\[
 \zeta_n=\min\{b,\eta\varepsilon/100,\beta_n^2/100\}.
\]
This definition keeps the tolerance within every reserved privacy budget and below a quadratic function of the prescribed failure probability. The finite integration procedure in Appendix~\ref{sec:finite} permits any such positive tolerance. Ratios between $e^{-\zeta_n}$ and $e^{\zeta_n}$ give total variation at most $e^{\zeta_n}-1=O(\beta_n^2)$, by the pointwise probability comparison and the exponential expansion at zero. Sequential coupling over the fixed number of calls therefore costs $O(\beta_n^2)=o(\beta_n)$, since confidence tends to zero. These multiplicative comparisons also preserve the expected loss, including fallback. Record and output rounding has deterministic error negligible relative to the fixed radius margin; capping cannot increase distance to the clean target. The rounded light classification is already covered by the enlarged core tests in Appendix~\ref{sec:finite}. No additional probability term is needed for these operations.

In the location regime implemented efficiently, use Corollary~\ref{cor:polynomial-confidence} at any fixed inverse-polynomial failure smaller than $\beta_n$. The guarantee here asserts neither inverse-polynomial failure for unrestricted regression nor a sharp quantile for the efficient regression procedure.

\section{The supporting Gaussian-mixture comparison}\label{app:mixture}
There is an additional issue in using this implication as evidence for a computational separation. We give the details for the fixed-confidence parameter range of Proposition~\ref{prop:formal}. The notation in this appendix belongs to the testing experiment, not to the private-estimation sample. Write $N$ for the number of samples in the mixture test of~\cite[Definition~5.12]{cdmm}, $\nu$ for its mixing weight and $h$ for the distance between component means. The parameters displayed in their Corollary~5.17 have
\[
 \nu=\Theta(\alpha^{4/3}/\varepsilon^{1/3}),\qquad
 h=\Theta((\varepsilon/\alpha)^{1/3}),\qquad
 N=o\bigl(d/(\alpha^{4/3}\varepsilon^{2/3})\bigr).
\]
These are the mixture parameters, distinct from our additive privacy parameter. Their Lemma~5.16 requires $N\nu^2\ge1$ as a hypothesis for its low-degree bound. Yet in Proposition~\ref{prop:formal},
\[
 N\nu^2=o(d\alpha^{4/3}/\varepsilon^{4/3})=o(1).
\]
The first estimate substitutes the sample and weight bounds. The second uses $n\alpha^{4/3}=o(1)$ at fixed $\varepsilon$ and sublinear dimension. Thus the cited low-degree lemma does not verify these parameters.

In fact, the specified mixture has \emph{unbounded degree-eight advantage} throughout this substitution. To see this, let $P$ and $Q$ be the alternative and null laws of the $N$ samples, with at least one sample. Under $Q$ all samples are independent standard Gaussian vectors. Under $P$, draw a uniform unit vector $U$ once. Conditional on $U$, each sample independently comes from one of two identity-covariance Gaussians of weights $1-\nu,\nu$ and respective shifts $-\nu hU,(1-\nu)hU$. These are precisely the laws of~\cite[Definition~5.12]{cdmm}.

Let $Y$ denote the first coordinate of the first sample. The degree-eight advantage of~\cite[Definition~4.4]{cdmm} is the supremum, over polynomials of degree at most eight with nonzero null norm, of the alternative mean divided by the null root mean square. For the polynomial $Y^8$ the denominator $(\E_Q Y^{16})^{1/2}$ is a constant since $Y$ is standard normal under the null.
\begin{samepage}
Its numerator satisfies
\[
 \E_P Y^8
 \ \ge\ \nu(1-\nu)^8 h^8\,\E U_1^8
 \ \ge\ \frac{\nu(1-\nu)^8 h^8}{d^4}
 \ =\ \Theta_\varepsilon\!\left(\frac{1}{\alpha^{4/3}d^4}\right).
\]
For the first bound retain only the rare component and apply conditional Jensen to the eighth power given $U$. For the second apply Jensen to the fourth power of $U_1^2$, whose mean is $1/d$ by symmetry and unit norm. The last estimate substitutes the mixture parameters and uses that $\nu$ tends to zero.\par
\end{samepage}
The denominator inside the order bound vanishes because it is the product of $n\alpha^{4/3}$ and $d^4/n$, both tending to zero under Proposition~\ref{prop:formal}. Thus even this single coordinate violates the required bounded moment ratio. The conclusion concerns the displayed mixture in this parameter range.

Unbounded advantage in this sense need not give a successful test with constant probability. Here one can examine testing directly. In this range $h/\sqrt d$ diverges, since substituting the accuracy gives $h^3/d^{3/2}$ of order $n\varepsilon^2/(d^{5/2}\sqrt{L_n})$. The latter ratio factors as $(n\varepsilon^2/(d^4L_n^2))d^{3/2}L_n^{3/2}$, by collecting the powers of $d$ and $L_n$. Its first factor diverges by the dimension hypothesis in Proposition~\ref{prop:formal}, and its remaining factors diverge under the standing dimension assumptions. Under the null all $N$ standard Gaussian vectors have norms at most $2\sqrt d$ with probability tending to one, by a union bound since $N$ is polynomially bounded in $n$ and $d\gg\log n$ by assumption. The mean vector of the rare component has norm $(1-\nu)h$. A draw from this component exceeds the norm cutoff with probability tending to one by the reverse triangle inequality and Gaussian concentration. Conditional on the existence of a rare draw, apply this bound to the first such draw and condition also on $U$. The bound is uniform over its index, so its vanishing failure probability is not multiplied by $N$. Whenever $N\nu$ stays bounded below by a positive constant, the chance of at least one rare draw is bounded below by $1-e^{-N\nu}$ by independence. The test that rejects when the maximum norm exceeds $2\sqrt d$ has null rejection probability tending to zero and alternative rejection probability at least $1-e^{-N\nu}-o(1)$. The latter bound follows from the probability of a rare draw and its conditional norm concentration. Hence its advantage is bounded below by a positive constant on such a sequence. If $N\nu$ diverges, its power tends to one.

\begin{samepage}
If $N\nu$ tends to zero, the probability of seeing any rare draw vanishes by the union bound. Conditional on no rare draw and a fixed direction, the common component has shift of length $\nu h$. Its $N$-fold product has total variation distance at most $\sqrt N\,\nu h/2$ from the null by the Gaussian relative entropy formula and Pinsker's inequality.\par
\end{samepage}
This tends to zero since $\sqrt{N\nu}$ vanishes and $\sqrt{\nu}\,h$ is of order $\alpha^{1/3}$ at fixed privacy. Averaging over directions preserves the bound. Including the event of a rare draw gives
\[
 \|P-Q\|_{\mathrm{TV}}\le N\nu+\sqrt N\,\nu h/2=o(1).
\]
The inequality combines the rare-draw union bound with convexity of total variation and the conditional Gaussian comparison; the equality uses both vanishing terms just established. Thus every measurable test has vanishing advantage in this case, despite the diverging degree-eight moment ratio.

These conclusions exhaust arbitrary parameter sequences after passage to subsequences. Every sequence of the nonnegative quantities $N\nu$ has a subsequence converging in the extended nonnegative real line. A zero limit gives the total-variation conclusion; a positive finite or infinite limit gives a positive lower bound and hence the maximum-norm test. Equivalently, any subsequence on which $N\nu$ is not bounded away from zero has a further subsequence tending to zero. A diverging polynomial moment can be driven by an event of vanishing probability, so it alone does not certify a successful test or a computational separation.

\section{Finite implementations and probability approximation}\label{sec:finite}
This appendix details how to preserve the privacy inequalities on arbitrary inputs. In the polynomial-time regimes the unused additive budget permits a small total variation error. Under pure privacy we approximate every output probability multiplicatively. We take grid spacings to be the largest dyadic powers no greater than the specified widths. Thus each spacing is within a factor two of its specification. Fix a common deterministic rule at ties. Algorithms on real observations access the records only through the indicated recordwise quantization. The bit bounds include implementing this map on rational inputs.

For arbitrary real privacy parameters the finite implementations are existence statements, with public rational lower approximations chosen for the given parameters. Approximate the positive multiplicative parameter to relative error at most $n^{-10}$. In a regime needing positive additive privacy use the same relative precision from below for it, deciding the branch with this more stringent parameter. In the saturated regimes one may simply take zero additive budget. The induced changes in the leading formulas are negligible, even at a crossover, by continuity of the minimum and the vanishing change in the logarithm. The uniform bit bounds use rational input parameters. A prescribed real confidence level can likewise be replaced by a rational value between half that level and the level itself.

\subsection{The efficient location procedure}
We detail how to retain privacy on arbitrary inputs. Preprocess by coordinate clipping as above and rounding to a dyadic grid of spacing at most $n^{-10}$, keeping endpoints inside the interval. This is a recordwise operation, so it preserves replacement adjacency. On the simultaneous clean event its mean error is at most $\sqrt d\,n^{-10}$ and the bounds on the center and radius have slack. Round and cap the intermediate center to the same mesh and the box $[-n^2,n^2]^d$ before use. These are postprocessings of the first step. For each fixed rounded center, round the projected records to coordinate error at most $2n^{-10}$ and use sensitivity $2(R+2\sqrt d\,n^{-10})/n$ in the second step. Round the Gaussian result on the same mesh and cap it at $n^2$ before the final deterministic postprocessing. All caps occur with negligible probability on clean inputs, and deterministic final rounding costs $O(\sqrt d\,n^{-10})$ in root mean square. Use a rational upper bound on $R$ and recompute the sensitivity at that bound, including grid error. Round the resulting $\sigma$ upwards as well, each relative error being $O(n^{-5})$. The ideal finite experiment rounds and caps the noisy scalar \emph{answers}, with the unperturbed query as their center. These operations are postprocessing. Discretizing the noise first and then shifting it by an arbitrary query would not justify the same argument.

These discrete noise laws can be sampled in worst-case polynomial time with uniform total variation error at most $\xi=n^{-20}\delta/(1+e^\varepsilon)$ (the chosen total-variation approximation tolerance) for the whole mechanism. The ideal rounded and capped scalar laws have polynomially many cells including two tails. Compute their probabilities to absolute errors below $\xi/(100d)$ divided by the number of cells. Laplace tails use exponentials. For the Gaussian cdf, outside standardized magnitude $C\sqrt{\log(n/\xi)}$ the discarded tail is below this precision for sufficiently large $C$. Inside, for real argument $t$, integrate the Taylor polynomial of $\exp(-t^2/2)$ with $O(\log(n/\xi))$ terms and a sufficiently large constant, using the factorial remainder for a nonpositive exponent. Square roots, logs and the normalizing constant can be computed to the same precision, for example by bisection, range reduction and convergent power series. Round certified nonnegative lower bounds on the probabilities down to dyadics with a common denominator, then distribute the remaining mass to obtain total one. The sum of the deficits before redistribution bounds total variation. Taking a few additional precision bits allows the indicated total variation bound by summing errors and coupling sequentially. If two kernels are within $\xi$ in total variation uniformly in the input, transferring a privacy inequality adds at most $(1+e^\varepsilon)\xi$ to its additive parameter. The bounded output makes the extra expected squared error $O(d\xi)$, since the oscillation of squared loss across the output ball at a fixed target is $O(d+\sqrt d\,\|T(D)\|)$ by expansion, and the expected target norm is at most $\sqrt d$ by conditional Jensen. This accounts both for privacy away from typical data and for the bit cost at the excess-risk scale.

\subsection{The efficient regression procedure}
For a bit implementation, cap the raw coordinates and responses at $n^3$ in absolute value and round them to mesh $n^{-40}$ or finer. Take rational upper bounds on the deterministic radii and noise scales with relative error at most $n^{-10}$. In a batch of size $m_{\mathrm{batch}}$, round each projected gradient to grid width at most $n^{-40}$ and add $2\sqrt d\,n^{-40}/m_{\mathrm{batch}}$ to the sensitivity at the rounded radius, using an upper approximation if needed. This accounts for the two rounded records in a replacement. Use the full sample size for the final correction. Draw each rounded and capped noisy update coordinate with center equal to the corresponding current coordinate plus the rounded-gradient average. Project the resulting vector onto the output ball, then grid it. Each of these operations on the noisy answer is postprocessing for fixed history. 

Work first with ideal noise and grid-rounded pilot iterates. On the clean event the cap is inactive and these roundings contribute at most $O(n^{-20})$ per step, by the polynomial bounds on the inputs, radii and inner products. More explicitly compare each run to its real, unclipped recursion. The reference run has clipping slack by increasing $C_K$. Couple its Gaussian noises and the gridded run's ideal Gaussian noises through the same standard normal draws. Use the same rounded public scales in both runs. These scales preserve the real-arithmetic induction by the available slack. If the incoming iterate error is at most $O(n^{-19})$, then each additional gradient error due to it is at most $O(n^{-11})$ by the bound $n^4$ on raw vector norms. This leaves the clipping decision inactive on the success event. With the iterate held fixed, coordinate rounding of the raw data changes each gradient by at most $O(n^{-20})$ by expansion, since covariates, responses and iterates have norms at most $n^4$ there. The common Gram update contracts iterate errors and output projection is nonexpansive. The errors from raw coordinates, gradient gridding and rounding the noisy iterates thus sum to at most $O(n^{-20}\log n)$ over all stages, closing the induction. The $n^6$ cap is inactive on this event by the same real update bounds. This also justifies using the real deleted runs for the accuracy analysis. Use capped discrete scalar Gaussian laws with total variation error over all steps at most $\delta n^{-20}/(1+e^\varepsilon)$ as above, enlarging the cap to $n^6$ for intermediate sums. This fits in the unused additive privacy budget and has negligible effect on the risk.
Here is an explicit, deliberately conservative implementation of the discrete noise sampling described above. Let $I$ be the bit length of the rational input records and let $P$ be the bit length of the privacy parameters. In the mean procedure, a scalar cap of $n^2$ and mesh $n^{-10}$ give $O(n^{12})$ cells per scalar law, by dividing the interval length by the mesh and adding the two tail cells. In regression, cap $n^6$ and mesh $n^{-40}$ give $O(n^{46})$ cells for the same reason. Compute the cell probabilities and a cumulative dyadic table, and draw using a uniformly sampled finite binary string. There are order $d$ scalar draws for the mean and order $d\log n$ for regression. Divide the total variation allowance among all these draws, uniformly over earlier rounded histories. In regression this requires an additional logarithmic factor in the reciprocal scalar error tolerance. For either procedure, projection of a rational vector followed by rounding can be done with exact comparisons of squared quantities after separating signs, so no separation promise at a grid boundary is needed. Each probability requires polynomial time in $P+\log n$ by the elementary-function approximations and total-variation budgets already specified. The resulting bit-operation costs are bounded by
\[
d n^{12}\operatorname{poly}(I+P+\log n)
\quad\text{and}\quad
d n^{46}\log n\,\operatorname{poly}(I+P+\log n),
\]
respectively. These expressions multiply the number of scalar laws by their cell counts and the polynomial cost per probability.

Input preprocessing and the rounded arithmetic are absorbed in the displayed polynomial factors. Storage can reuse the table between successive draws. All stored probabilities, coordinates, and iterates have polynomial bit length. The constants and polynomial factors may depend on the fixed privacy and dimension exponents; for Corollary~\ref{cor:polynomial-confidence} they may also depend on its fixed confidence exponent. These coarse bounds establish uniform polynomial time without asserting a fast implementation.

\subsection{The unrestricted procedures}
For finite precision use rational approximations to the free positive parameters with relative error $O(n^{-10})$, keeping the indicated slack. Choose integer cutoffs by taking ceilings of certified upper bounds with additive error below one, which increases them by at most one beyond the stated ceilings. Use the rationalized values to define dependent parameters \emph{exactly}. In particular retain $\lambda=\varepsilon'/(2s)$ for the pointwise privacy calibration and set $\kappa=d/\lambda$ in the heavy construction for the exact critical curvature. Independent rounding of this pair could violate the radial hypothesis. Round the light norm cap inward and use a rational upper bound for $B$. All noncritical curvature, clipping, normalizer and translation comparisons have slack larger than these perturbations. In particular the Hessian bounds use only the orders of the integral cutoffs. Pilot outputs may be rounded inward so they remain in their norm balls, by first reducing each projection radius by the maximum Euclidean rounding error. 

Clip initial scalar inputs at $n^3$, use dyadic mesh at most $n^{-50}$ in the pilot procedures and round the transformed records to that accuracy after norm capping. In the cap use a slightly smaller rational radius so all rounded records obey the final bound. For regression the opposite pilots remain independent of the corresponding unrounded half conditional on $\theta$. All clean estimates apply to the original sample, since the scalar roundings change the gradient, its projection and the averages by at most $O(n^{-20})$ on the clean event. This follows by expanding the inner products using $\|x_i\|,|y_i|,\|w_j\|\le n^4$ (the polynomial norm bounds on the clean event) and $d\le n$ (by the standing dimensional restriction). The strict slack in the core tests absorbs these changes for a fixed set of retained records. We handle the discontinuous light classification separately below. Norm and operator tests in the finite good-set definitions can be made exact by using rational thresholds, squared norms and positive semidefiniteness. The signed subset constraints involve a finite enumeration. A rounded output can first be formed by capping $z$ coordinatewise at $n^6$ and rounding to the same mesh. On the clean event the sum of all capped contributions has norm at most $nB$. Thus coordinate capping at $n^6$ can only decrease distance to this sum. The same applies after light translation if the cap is imposed on the translated output. The probability of hitting a cap is negligible by the gamma comparison, and subsequent deterministic projection and rounding cost $o(d s_0/n)$ in root mean square.

More explicitly, conditional on any pilot values the exact probabilities of the finite output cells and the symbol are positive computable reals. Enumerate full lists on the finite grid for $\widehat{Z}$. On any bounded box one can compute $f_D$ to arbitrary error using a mesh of the unit ball and the explicit Lipschitz bound $\|z\|+\kappa+nB$ on its maximand. The function of $z$ is itself one-Lipschitz. The bound $p_D(z)\le \exp(\lambda(\kappa/2+ns-\|z\|))$ (by the bounded directional score and the linear lower growth of its conjugate) controls unbounded integration tails. Integrate on boxes to increasing precision, splitting at cell boundaries. The symbol probability is at least $1-a_D>0$ (by the logistic acceptance-factor definition). Hence finite enumeration and interval refinement suffice to replace all probabilities, after normalization, by a dyadic distribution within multiplicative factors $\exp(\pm b)$, including the symbol. For example, first isolate every probability within a relative interval of width $b/10$, then use a common dyadic mesh much smaller than $b$ times the smallest lower endpoint divided by the number of cells. The resulting change in log privacy ratios is at most $2b$ and the total budget $\eta\varepsilon+\varepsilon'+5b$ is below $\varepsilon$. The pilot budget includes its own rounding as in the earlier construction. The conditional risk changes by at most the multiplicative factor $e^b=1+o(1)$ (because the normalizer budget tends to zero). This argument gives a finite implementation without claiming polynomial time.

For finite precision classify using the record and pilot grid, with a rational threshold within $n^{-10}$ of $a$. A record selected as heavy on the clean event then has unrounded absolute residual at least $a-O(n^{-10})$. This inclusion suffices in the exponential Markov bound. Use the enlarged event for each fixed candidate heavy subset before taking the union bound, conditional only on $\theta$ and the opposite pilot. The change to the lower endpoint of the tail integral modifies its exponent by $O(a n^{-10})$, absorbed by the existing logarithmic slack. Every grid-light record likewise has unrounded absolute residual at most $a+O(n^{-10})$, so the light norm cap stays inactive on the clean event. Either classification retains the same contribution in the sum of the two lists up to rounding. Round the record vectors first and translate on the finite grid, with caps and constants rounded within the stated slack. Approximate the probabilities of the final bounded cells of the ideal translated kernel multiplicatively as before. Alternatively use total variation error $\le n^{-20}\delta/(1+e^\varepsilon)$ (the chosen total-variation tolerance for probability discretization) here, which fits within the unused additive privacy budget. Adaptive composition with the pure pilot costs at most $(\varepsilon,\delta)$. 

\section*{AI Use Statement}
The authors used OpenAI's GPT-6.3 Astra and Google's
Gemini 4 Neon to assist with the development and refinement
of mathematical arguments, exploration of proof strategies,
technical review, literature searches, and manuscript
preparation. The authors take full responsibility for
all results, proofs, and claims presented in this paper.

\let\originalbibliography\thebibliography
\renewcommand{\thebibliography}[1]{\originalbibliography{#1}%
  \setlength{\itemsep}{2pt plus 1pt minus .5pt}\setlength{\parsep}{1pt}}
\bibliographystyle{plain}
\bibliography{Private_Gaussian_Estimation}
\end{document}